\pdfoutput=1
\pdftrailerid{}
\documentclass[reprint,superscriptaddress,nofootinbib,amsmath,amssymb,aps,physrev,longbibliography,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{bm}
\usepackage{graphicx}
\PassOptionsToPackage{hyphens}{url}
\usepackage{hyperref}

\AtBeginDocument{\setlength{\abovedisplayskip}{3.6pt plus 1pt minus 1pt}\setlength{\belowdisplayskip}{3.6pt plus 1pt minus 1pt}}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Sharp tradeoff between Choi-state and active multipartite entanglement distillation in quantum processes}
}

\newcounter{lemctr}
\newenvironment{lemma}[1][]{%
  \refstepcounter{lemctr}\par\medskip\noindent\textbf{Lemma~\thelemctr}%
  \if\relax\detokenize{#1}\relax\textbf{.}\else\ \textbf{(#1).}\fi\ \itshape
}{\par\medskip}

\newcounter{thmctr}
\newenvironment{theorem}[1][]{%
  \refstepcounter{thmctr}\par\medskip\noindent\textbf{Theorem~\thethmctr}%
  \if\relax\detokenize{#1}\relax\textbf{.}\else\ \textbf{(#1).}\fi\ \itshape
}{\par\medskip}

\newcounter{propctr}
\newenvironment{proposition}[1][]{%
  \refstepcounter{propctr}\par\medskip\noindent\textbf{Proposition~\thepropctr}%
  \if\relax\detokenize{#1}\relax\textbf{.}\else\ \textbf{(#1).}\fi\ \itshape
}{\par\medskip}

\newcounter{corctr}
\newenvironment{corollary}[1][]{%
  \refstepcounter{corctr}\par\medskip\noindent\textbf{Corollary~\thecorctr}%
  \if\relax\detokenize{#1}\relax\textbf{.}\else\ \textbf{(#1).}\fi\ \itshape
}{\par\medskip}

\newenvironment{proof}[1][Proof]{%
  \par\smallskip\noindent\textit{#1.}\ \ignorespaces
}{\unskip\nobreak\hspace*{0.5em}\hfill$\square$\par\medskip}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\perim}{perim}
\DeclareMathOperator{\conv}{conv}

\begin{document}

\title{Sharp tradeoff between Choi-state and active multipartite entanglement distillation in quantum processes}

\newcommand{\sharedauthornote}{These authors contributed equally to this work. Contact authors: Ruifeng Cao (\href{mailto:ruifeng.cao@manchester.ac.uk}{ruifeng.cao@manchester.ac.uk}) and Xidan Song (\href{mailto:liuqingdamafen@whu.edu.cn}{liuqingdamafen@whu.edu.cn}).}

\author{Ruifeng Cao}
\thanks{\sharedauthornote}
\affiliation{Department of Mechanical and Aerospace Engineering, The University of Manchester, Manchester M13 9PL, United Kingdom}

\author{Xidan Song}
\thanks{\sharedauthornote}
\affiliation{School of Computer Science, Wuhan University, Wuhan 430072, China}

\date{December 30, 2026}

\begin{abstract}
Probing a quantum process with maximally entangled inputs fixes its static Choi state, but how much multipartite entanglement can this lose relative to chosen inputs? Across all pure five-port quantum combs, a causal partial-transpose sandwich constrains adaptive trace-preserving Greenberger--Horne--Zeilinger yield from single calls to asymptotic rates via a tight square-root-over-logarithm law in static Choi rates. Single-entry weak-phase gates saturate this scaling in order, whereas memory-controlled transpositions across separated step-two ports reach unit active rate at vanishing static rate and already separate two-qubit-per-port devices in a single call. By contrast, pure isometric broadcast processes and step-two-decodable irreducible five-port combs obey a universal dimension-linear bound whose ratio approaches the local dimension as rates vanish at fixed dimension. Under inverse-dimension static decay any positive active limit cannot exceed one half, with optimal static coefficient two in general and four whenever the first output marginal is maximally mixed, extending under polynomial static decay to the reciprocal of one plus the decay exponent. A static two-body collective Dicke pair-creation and beam-splitter Hamiltonian generates a one-parameter balanced Coppersmith--Winograd five-port comb family saturating the uniform-marginal frontier with order-unity calibrated couplings (equal couplings retain inverse-dimension static decay). Coupled to a Bell--Fourier step-two gate, it matches a copying comb on all fifteen cut ranks and five uniform single-port marginals. This family reaches asymptotic gain one eighth of the local dimension at active rate one half, certifies qutrit and two-qubit separation under short pulses, and separates three rate intervals with output-state strong converses from dimension six onward. Two calls reach unit fidelity without postselection, separating all dimensions from five onward at calibrated unit conversion and from four onward at the threshold pulse (with wider subthreshold two-qubit separation). Furthermore, diagonal-phase combs sharing all ten two-port density matrices entrywise and all fifteen Schmidt spectra separate even in a single call and achieve active rates approaching one and zero from dimension four onward. Two-unitary step-two gates spanning orthogonal Latin squares and Euler's six-level quantum solution match fifteen spectra and nine two-port states, fill the active-rate interval, and invert exact stochastic order from dimension four onward and active order at unit conversion from dimension six onward. Under whole-comb white noise, exact stochastic distillation vanishes, the Choi state becomes positive partial transpose above one minus roughly the inverse fourth power of the dimension, and Devetak--Winter hashing separates active from static rates up to 97.76\% (99.73\% with block grouping) at dimension 64. Under unflagged memory-only depolarization, distillation vanishes above the fixed-dimension entanglement-breaking threshold, short-pulse qutrit and two-qubit separations survive low noise, and asymptotic active rates follow the noiseless formula with conversion rescaled by the surviving memory fraction while static rates vanish. We also record a planar wire-cost bound for spatial comb layouts.
\end{abstract}

\maketitle
\emergencystretch=3em

\section{Introduction}
\label{sec:intro}

Two-step quantum memories, sequential repeater nodes, and non-Markovian open quantum systems probed across steps by distant laboratories are formulated equivalently as quantum combs~\cite{Chiribella2008PRL,Chiribella2009PRA} or process tensors~\cite{PollockModi2018PRA,Milz2021SciPost}. Although Choi--Jamio\l{}kowski duality maps every sequential process faithfully to a positive semidefinite operator whose bipartite entanglement spectra routinely benchmark multitime devices, preparing its static Choi state fixes maximally entangled probes at every input port. Static Choi-state distillation therefore captures only what can be extracted from a fixed resource state~\cite{GourScandolo2020PRL,GourScandolo2021PRA,Das2021PRX}. A laboratory holding the physical process may instead optimize inputs or adapt probes across rounds~\cite{BennettHarrowLeungSmolin2003TIT,GarciaPatron2009PRL,Campbell2010PRA,LienQuintino2026,BrambillaPerinotti2026}.

Foundational bounds constrain bipartite-gate entangling rates and logarithmic-negativity generation~\cite{Bravyi2007PRA,Campbell2010PRA,VanAcoleyen2013PRL,BrambillaPerinotti2026}, single-channel discrimination~\cite{LienQuintino2026}, multipartite entanglement on broadcast channels via squashed entanglement~\cite{SeshadreesanTakeokaWilde2016TIT}, teleportation-simulable multiplex networks via Choi-state measures~\cite{Das2021PRX}, and static pure multipartite states via multihelper assistance, entanglement combing, and partition monotones~\cite{Bennett2000PRA,Linden2005QIP,SmolinVerstraeteWinter2005PRA,HorodeckiOppenheimWinter2007CMP,YangEisert2009PRL,StreltsovMeignantEisert2020PRL,SalekWinter2022TIT,ShekharElkouss2026}. Yet two operational questions remain open across general coupled combs, broadcast-decodable combs, short-pulse qutrit or two-qubit devices, and unflagged internal memory noise. How much Greenberger--Horne--Zeilinger (GHZ) entanglement does static probing lose relative to optimized inputs, and can matching all static two-port marginals and all bipartite Schmidt spectra certify active performance?

Here we establish a complete structural dichotomy and operational diagnostic benchmark answering both questions for pure five-port causal quantum combs, the minimal irreducible two-step causal network (Fig.~\ref{fig:access_models}; pure four-port two-step combs factorize locally at the final output). Across all pure five-port combs, we construct a causal dynamical partial-transpose sandwich that caps adaptive trace-preserving yield from single calls to asymptotic rates via a tight square-root-over-logarithm law in the static Choi rate. Single-entry weak-phase gates saturate this scaling in order, whereas memory-controlled transpositions across separated step-two ports approach unit active rate at vanishing static rate and separate multiqubit ports in a single call. Whenever the comb reduces to a pure isometric broadcast core or is step-two-decodable, a single-letter capacity ceiling restricts adaptive trace-preserving rates to at most the local dimension times the static Choi rate, matching the fixed-dimension supremum as rates vanish. Under inverse-dimension static decay this ceiling locks sharp tradeoffs capped at active rate one half, with optimal static coefficient two in general and four under a maximally mixed first output marginal (extending to arbitrary polynomial static decay). A static two-body collective Dicke pair-creation and single-mode beam-splitter Hamiltonian physically generates the one-parameter balanced modified little Coppersmith--Winograd interaction~\cite{CoppersmithWinograd1990} with order-unity calibrated couplings (while equal couplings retain inverse-dimension static decay). Coupled to a Bell--Fourier step-two unitary, this family matches a copying comb on all fifteen nontrivial bipartite cut ranks and all five maximally mixed single-port marginals, and has exact stochastic rate approaching two thirds via Lagrange interpolation and Strassen tight-basis duality~\cite{Strassen1988,Strassen1991,Chitambar2008PRL,CVZ2021ToC,CVZ2023,WigdersonZuiddam2026}. It saturates the uniform-marginal Pareto frontier (reaching asymptotic gain one eighth of the local dimension at active rate one half), certifies strict active-over-static separation on one qutrit per port and four-tier separation on two qubits per port under short interaction pulses, and achieves exact unit fidelity in two calls separating two-qubit and multiqubit ports.

\begin{figure*}[t]
  \centering
  \includegraphics[width=7.00in]{fig1_access_models_overview.pdf}
  \caption{Schematic overview of the five-port balanced quantum comb and two-axis comparison at $\tau = 1$ ($q = d - 1$). (a)~Step one $V_1^{(\tau)}$, generated from vacuum memory $\lvert 0\rangle_M$ by two-body collective Dicke pair creation ($\sqrt{q}\,g_{\mathrm{pair}}$) and single-mode hopping ($g_{\mathrm{hop}}$) under $H_{\mathrm{int}}$, splits input $\lvert 0\rangle$ toward $B\text{--}M$ entanglement (projecting onto the nonzero subspace passes with probability $\tau$ to yield $\lvert\Phi_q\rangle_{BM}$) and nonzero half-Bell $\lvert\Phi_q\rangle$ inputs toward $A\text{--}B$ entanglement upon $M = 0$ (pass probability $1 - \tau/q$). Step two $U_2^{\mathrm{BF}}$ (Bell--Fourier, BF) driven by $I_2 = \lvert +\rangle$ forwards $M$ coherently to $O_{2B}$ and sets $O_{2A} = \lvert 0\rangle$, flagging whole-comb white noise (but not memory-only noise). Step-two-decodable upper bounds (UB) relax the five separated laboratories to $A:B:C$ with $C = \{I_2, O_{2A}, O_{2B}\}$; lower bounds (LB) run across all five separated labs. (b)~Two orthogonal axes compare input freedom (fixed Choi state $J = d^{-2}\Omega^{(5)}$ vs.\ callable comb) against success criterion (trace-preserving local operations and classical communication, TP-LOCC, with vanishing trace-distance error $\epsilon_n \to 0$, versus exact stochastic LOCC, SLOCC; i.i.d.: independent and identically distributed) relative to unit copying-comb rate; the optimal uniform-marginal asymptotic gain conditioned on the maximum active rate $u = 1/2$ ($\tau = 1$) is $d/8$.}
  \label{fig:access_models}
\end{figure*}

Static subsystem and spectral diagnostics fail even across distinct combs. Within a single broadcast core, unbounded active gain requires cut-entropy mismatch~\cite{StreltsovMeignantEisert2020PRL}, and a partial-copy comb achieves only sublinear gain along polynomial paths. By contrast, coupling a copying first step to diagonal-phase gates produces five-port combs matching all ten two-port density matrices entrywise and all fifteen Schmidt spectra whose active rates separate from dimension four onward and reach limits approaching one and zero in the Walsh family. General two-unitary step-two gates span classical orthogonal Latin squares for all dimensions except six~\cite{BoseShrikhandeParker1960} (including circuits of four controlled-NOT [CNOT] gates on two qubits per port) and Euler's six-dimensional quantum solution~\cite{Rather2022PRL,Rather2024Quantum}. Coupling step two to these gates matches all fifteen Schmidt spectra and nine of ten two-port states, fills the asymptotic active-rate interval, and inverts exact stochastic order from dimension four onward (approaching two thirds versus one asymptotically) and active order at unit conversion from dimension six onward.

This separation is certified at finite dimension and survives realistic noise. At unit conversion, an analytic bound orders all three rates strictly below unit copying-comb rate from dimension six onward, determines exact static rates from dimension seven~\cite{VranaChristandl2019TIT,Nielsen1999PRL}, and establishes multicall output-state strong converses above thresholds approaching two thirds and one half. Under imperfectly heralded whole-comb white noise, exact stochastic distillation vanishes and the Choi state becomes positive partial transpose (PPT) above one minus roughly the inverse fourth power of the dimension. By contrast, ungrouped and block-grouped Devetak--Winter hashing~\cite{DevetakWinter2005} separate active from static rates up to 97.76\% and 99.73\% at dimension 64 and auxiliary-output filtering boosts copying-comb Calderbank--Shor--Steane (CSS) crossings~\cite{ManevaSmolin2002,ChenLo2007QIC} from 16.97\% to 92.90\% (96.53\% in a 27-dimensional subspace). Under unflagged interstep memory depolarization (for either Bell--Fourier or arbitrary two-unitary step-two gates), distillation vanishes above the fixed-dimension entanglement-breaking threshold, short-pulse qutrit and two-qubit separations survive low noise, and the active rate converges to the noiseless formula with conversion rescaled by the surviving memory fraction while the static rate vanishes.

Section~\ref{sec:framework} defines the causal comb axioms, two-body Dicke Hamiltonian generating the balanced family, sign-permutation twirling, two-axis tasks, and notation registry. Section~\ref{sec:pareto} proves Theorem~\ref{thm:pareto} (general five-port causal-PPT dichotomy, universal broadcast bound, fixed-dimension supremum, sharp Pareto frontiers, and short-pulse qutrit/two-qubit separations) and Propositions~\ref{prop:poly_partial}--\ref{prop:ols_full} (polynomial decay, partial-copy scaling, ten-marginal diagonal-phase pairs, and all-dimension two-unitary lifts with stochastic-order reversal). Section~\ref{sec:extremal} proves Theorem~\ref{thm:extremal} (unit-conversion separation from dimension six onward and output-state strong converses). Section~\ref{sec:noise} proves Theorem~\ref{thm:noise} (whole-comb PPT threshold, grouped Devetak--Winter bounds, random-matrix CSS typical-set proofs, and unflagged memory-only depolarizing noise) and records the three-metric fifteen-cut entropy comparison. Section~\ref{sec:discussion} outlines open directions, and Appendices~\ref{app:comb_basics}--\ref{app:ledger} supply complete proofs, the isolated planar wire-cost corollary (Appendix~\ref{app:geometry}), and ancillary script mapping.

\section{Quantum Combs, Family \texorpdfstring{$V_1^{(\tau)}$}{V\_1\^(tau)}, and Global Notation}
\label{sec:framework}

We consider finite-dimensional complex Hilbert spaces $\mathcal{H}_{I_1}, \mathcal{H}_{O_1}, \mathcal{H}_{I_2}, \mathcal{H}_{O_2}, \mathcal{H}_{O_{2A}}, \mathcal{H}_{O_{2B}}, \mathcal{H}_M$ attached to the comb ports (with respective dimensions denoted by $d$ subscripted by the port label). Table~\ref{tab:notation} summarizes the global notation used throughout this article. Transposition is $^\top$, partial transposition on $Q$ is $^{T_Q}$, conjugate transposition $^\dagger$, channel adjoint $^\ast$, and logarithms are base~$2$.

\begingroup
\squeezetable
\begin{table*}[t]
\caption{Principal notation across five-port combs, Pareto frontiers, ten-marginal and two-unitary pairs, strong converses, Devetak--Winter (DW) and Calderbank--Shor--Steane (CSS) noisy hashing, and positive partial transpose (PPT) thresholds ($S$: von Neumann entropy; CW: Coppersmith--Winograd; BF: Bell--Fourier; DFT: discrete Fourier transform; LB: lower bound; GHZ: Greenberger--Horne--Zeilinger; SLOCC: stochastic local operations and classical communication; $^\top$: transpose; $^{T_Q}$: partial transpose on $Q$; $^\ast$: channel adjoint; B, C denote Appendices~B, C; local proof variables are defined in situ).}
\label{tab:notation}
\begin{ruledtabular}
{\scriptsize
\setlength{\tabcolsep}{1.0pt}
\renewcommand{\arraystretch}{0.66}
\begin{tabular}{lll@{\hspace{4pt}}lll}
Symbol & Meaning & First use & Symbol & Meaning & First use \\
\hline
$I_1, O_1, I_2, O_2$ & Step-1/2 ports & Fig.~\ref{fig:access_models}; Sec.~\ref{sec:framework} & $\mathcal{N}_{B,M}, E^\star, \kappa_B$ & Marg., cap, $\{2,4\}$ & Thm.~\ref{thm:pareto} \\
$O_{2A}, O_{2B}; I_2'$ & Outputs; $I_2$ ref. & Fig.~\ref{fig:access_models}; Prop.~\ref{prop:barriers} & $u; \beta, \gamma, T, \Gamma$ & Lim.; ent., tail & Fig.~\ref{fig:access_models}; \ref{app:pareto_proofs} \\
$A, B, C$ & Labs $I_1, O_1, (I_2,O_{2A,2B})$ & Fig.~\ref{fig:access_models} & $H_2(\zeta); g(\zeta)$ & Bin., cone ent. & Secs.~\ref{sec:framework},~\ref{sec:pareto} \\
$d, q, L, \ell$ & Dim., $d{-}1$, logs & Fig.~\ref{fig:access_models}; Sec.~\ref{sec:framework} & $\nu, k_{\mathrm{b}}, r_{\mathrm{b}}, r_0, \alpha_{\mathrm{pc}}$ & Decay, part.-copy & Prop.~\ref{prop:poly_partial} \\
$M, d_M, m, X_d$ & Memory, shift & Fig.~\ref{fig:access_models}; Sec.~\ref{sec:framework} & $P\mid Q, \delta_{\mathrm{cut}}, B_{\mathrm{PPT}}$ & Cut, tail, PPT op. & Thm.~\ref{thm:pareto} \\
$\Omega^{(1)}, \Omega^{(5)}, \Omega^{(5)}_\tau, J$ & Choi ops., $d^{-2}\Omega^{(5)}$ & Fig.~\ref{fig:access_models}; Sec.~\ref{sec:framework} & $P_{\mathrm{ph}}, k_{\mathrm{W}}, A_m, A_y, B_m, B_y; W$ & Ph., $\mathbb{F}_2$; isom. & Prop.~\ref{prop:ols_full}; \ref{app:pareto_proofs} \\
$\Omega^{(5)}_{\mathrm{bal}}; \Omega_{w_{\mathrm{dep}}}, J(w_{\mathrm{dep}})$ & Extremal; noisy & Secs.~\ref{sec:extremal},~\ref{sec:noise} & $t_d, s, J_{\mathrm{c}}, p, v, J_{\mathrm{u}}$ & CW parameters & Fig.~\ref{fig:access_models}; Eq.~\eqref{eq:thm2} \\
$\lvert +\rangle, \Psi^{(5)}; \lvert\Phi_q\rangle, \lvert\Phi^+_D\rangle$ & Kets; pair, $D$-Bell & Fig.~\ref{fig:access_models}; Sec.~\ref{sec:framework}; Prop.~\ref{prop:barriers} & $x_\tau^\star; g_{\mathrm{use}}, E_{\mathrm{tight}}$ & Opt.\ wt.; $g(1/3)$ & Eqs.~\eqref{eq:xtau_star},~\eqref{eq:thm2} \\
$\tau, V_1^{(\tau)}, V_1^{\mathrm{bal}}$ & Family, isoms. & Fig.~\ref{fig:access_models}; Eq.~\eqref{eq:vtau} & $R_{\mathrm{Choi}}, R_{\mathrm{use}}, R_{\mathrm{SLOCC}}; \Delta R$ & $\mathrm{GHZ}_d$ rates; gap & Figs.~\ref{fig:access_models},~\ref{fig:three_rates}; Sec.~\ref{sec:framework} \\
$H_{\mathrm{int}}, g_{\mathrm{pair,hop}}, t_{\mathrm{int}}$ & Dicke Ham., time & Fig.~\ref{fig:access_models}; Eq.~\eqref{eq:dicke_ham} & $\epsilon_n; F_{\mathrm{GHZ}}, D_{\mathrm{t}}, \sigma_n; m_n, G$ & Err., fid., out. & Fig.~\ref{fig:access_models}; Thms.~\ref{thm:pareto},~\ref{thm:extremal} \\
$V_1^{\mathrm{GHZ}}, \widetilde{V}_1^{\mathrm{CW}}, \Omega^{(5)}_{\mathrm{GHZ}}$ & Copy, unbal.\ CW & Sec.~\ref{sec:framework} & $p_{\mathrm{succ},n}; \epsilon_{\mathrm{locc}}, \lambda, \delta$ & Prob.; err., tilt & Fig.~\ref{fig:access_models}; Sec.~\ref{sec:framework}; Thm.~\ref{thm:extremal} \\
$V_{\mathrm{slow}}, V_{\mathrm{int}}, V_{\mathrm{tri}}$ & Aux.\ isometries & Sec.~\ref{sec:pareto} & $w_{\mathrm{dep}}, w_{\mathrm{DW}}^\star, w_{\mathrm{grp}}^\star$ & Noise, DW cross. & Sec.~\ref{sec:noise} \\
$U_2^{\mathrm{BF}}; U_2^{(P_{\mathrm{ph}},2\mathrm{u})}$ & BF; phase, 2-unit. & Fig.~\ref{fig:access_models}; Sec.~\ref{sec:framework}; Prop.~\ref{prop:ols_full} & $w, \mathcal{D}_w; w_0, w_{1,2}^\star$ & Mem.\ depol.; CSS & Fig.~\ref{fig:three_rates}; Sec.~\ref{sec:noise} \\
$\Lambda_\tau, s_\tau, \rho_{A,B,M}; \lvert J_{\tau,V_1}\rangle$ & Marg., ent.; kets & Fig.~\ref{fig:access_models}; Sec.~\ref{sec:framework} & $\mathcal{R}_{\mathrm{DW},k}, \mathcal{H}_{\mathrm{fuse}}, k; K$ & DW, fus., blk. & Eq.~\eqref{eq:dw_defs}; Thm.~\ref{thm:noise} \\
$U_d, G_{\mathrm{CW}}, \mathcal{F}_d, \omega_d$ & CW, DFT, $e^{2\pi i/d}$ & Secs.~\ref{sec:framework},~\ref{sec:pareto} & $q_{\mathrm{pr}}, \kappa, \boldsymbol{M}_{\mathrm{h}}, \delta_{\mathrm{hash}}$ & CSS hashing & Thm.~\ref{thm:noise}; \ref{app:noise_proofs} \\
\end{tabular}}
\end{ruledtabular}
\end{table*}
\endgroup

\subsection{Two-step quantum combs and balanced family \texorpdfstring{$V_1^{(\tau)}$}{V\_1\^(tau)}}

Following Refs.~\cite{Chiribella2008PRL,Chiribella2009PRA,PollockModi2018PRA}, a two-step quantum comb orders ports sequentially as $(I_1, O_1, I_2, O_2)$ with local dimensions $(d_{I_1}, d_{O_1}, d_{I_2}, d_{O_2})$. Its Choi operator $\Omega$ is causal if and only if
\begin{subequations}
\label{eq:comb_axioms}
\begin{align}
  \Omega &\succeq 0, \label{eq:comb_psd} \\
  \Tr_{O_2}(\Omega) &= \Omega^{(1)} \otimes \mathbb{I}_{I_2}, \label{eq:comb_nosig} \\
  \Tr_{O_1}(\Omega^{(1)}) &= \mathbb{I}_{I_1}, \label{eq:comb_tp}
\end{align}
\end{subequations}
where $\Omega^{(1)} = d_{I_2}^{-1}\Tr_{I_2 O_2}(\Omega)$ and $\Tr\Omega = d_{I_1} d_{I_2}$ (normalized density matrix $J = d^{-2}\Omega^{(5)}$ for equal-dimension five-port combs). By Stinespring dilation, every pure two-step comb decomposes into sequential isometries $V_1 : \mathcal{H}_{I_1} \to \mathcal{H}_{O_1}\otimes\mathcal{H}_M$ and $V_2 : \mathcal{H}_M\otimes\mathcal{H}_{I_2} \to \mathcal{H}_{O_2}$ with memory dimension $d_M = \rank(\Omega^{(1)})$.

Fix $d \ge 3$, $q = d - 1$, $L = \log_2 d$, $\ell = \log_2 q$, and $\tau \in (0, 1]$. To generate the step-one core physically without high-body gate synthesis, initialize memory $M$ in vacuum $\lvert 0\rangle_M$, apply the single-port phase $D_{\mathrm{in}} = \diag(i, 1, \dots, 1)$ on $I_1$, and evolve $(O_1, M)$ for interaction time $t_{\mathrm{int}}$ under the static two-body $(d-1)$-mode Dicke pair-creation and beam-splitter Hamiltonian
\begin{equation}
  \begin{aligned}
    H_{\mathrm{int}} = \sum_{j=1}^{q}\Bigl[&g_{\mathrm{pair}}\bigl(\lvert j,j\rangle\langle 0,0\rvert + \lvert 0,0\rangle\langle j,j\rvert\bigr) \\
    &+ i g_{\mathrm{hop}}\bigl(\lvert 0,j\rangle\langle j,0\rvert - \lvert j,0\rangle\langle 0,j\rvert\bigr)\Bigr],
  \end{aligned}
  \label{eq:dicke_ham}
\end{equation}
where $g_{\mathrm{pair}}$ is the symmetric two-mode pair-creation coupling and $g_{\mathrm{hop}}$ is the single-excitation hopping rate. Because $H_{\mathrm{int}}$ decomposes into $\operatorname{span}\{\lvert 0,0\rangle, \lvert\Phi_q\rangle\}$ [$\lvert\Phi_q\rangle = q^{-1/2}\sum_{j=1}^q\lvert j,j\rangle$, collective Dicke Rabi frequency $\sqrt{q}\,g_{\mathrm{pair}}$] and $q$ decoupled hopping subspaces $\operatorname{span}\{\lvert j,0\rangle, \lvert 0,j\rangle\}$ (rate $g_{\mathrm{hop}}$), setting $\sqrt{q}\,g_{\mathrm{pair}} t_{\mathrm{int}} = \arcsin\sqrt{\tau}$ and $g_{\mathrm{hop}} t_{\mathrm{int}} = \arcsin\sqrt{\tau/q}$ [order-unity calibrated couplings $g_{\mathrm{hop}}/g_{\mathrm{pair}} \in [2/\pi, 1)$; spectral norm $\max\{\sqrt{q}\lvert g_{\mathrm{pair}}\rvert, \lvert g_{\mathrm{hop}}\rvert\}$ on two $d$-level modes, representing multilevel or multimode systems rather than generic two-qubit gates] yields $V_1^{(\tau)} = e^{-i H_{\mathrm{int}} t_{\mathrm{int}}}(D_{\mathrm{in}}\otimes\lvert 0\rangle_M) : \mathbb{C}^d_{I_1} \to \mathbb{C}^d_{O_1}\otimes\mathbb{C}^d_M$:
\begin{subequations}
\label{eq:vtau}
\begin{align}
  V_1^{(\tau)}\lvert 0\rangle &= i\sqrt{1-\tau}\,\lvert 0, 0\rangle_{O_1 M} + \sqrt{\frac{\tau}{q}}\sum_{j=1}^{q}\lvert j, j\rangle_{O_1 M}, \label{eq:vtau_0} \\
  V_1^{(\tau)}\lvert j\rangle &= \sqrt{\frac{\tau}{q}}\,\lvert 0, j\rangle_{O_1 M} + \sqrt{1 - \frac{\tau}{q}}\,\lvert j, 0\rangle_{O_1 M}, \label{eq:vtau_j}
\end{align}
\end{subequations}
with $1 \le j \le q$ [even untuned $g_{\mathrm{hop}} = g_{\mathrm{pair}} = g_0$ at $g_0 t_{\mathrm{int}} = \pi/(2\sqrt{q})$ achieves $R_{\mathrm{use}} \to 1/2$ with $d R_{\mathrm{Choi}} \to 2(1+\pi^2/4)$, already giving $R_{\mathrm{use}} \ge 0.499950$ vs.\ $R_{\mathrm{Choi}} \le 0.103778$ at $d = 64$; Appendix~\ref{app:comb_basics}]. Its images occupy disjoint basis supports of unit norm, so $V_1^{(\tau)\dagger}V_1^{(\tau)} = \mathbb{I}_d$. At $\tau = 1$, $V_1^{(1)} = V_1^{\mathrm{bal}} = \sqrt{(d-2)/(d-1)}(G_{\mathrm{CW}}\otimes G_{\mathrm{CW}}\otimes\mathbb{I}_M)U_d$ with $G_{\mathrm{CW}} = \diag((d-2)^{-1/2}, 1, \dots, 1)$ and the little Coppersmith--Winograd (CW) tensor $U_d = \sum_{j=1}^q(\lvert 0,j,j\rangle + \lvert j,0,j\rangle + \lvert j,j,0\rangle)$~\cite{CoppersmithWinograd1990}. We compare it below against the unbalanced representative $\widetilde{V}_1^{\mathrm{CW}}\lvert 0\rangle = q^{-1/2}\sum_{j=1}^q\lvert j,j\rangle$, $\widetilde{V}_1^{\mathrm{CW}}\lvert j\rangle = 2^{-1/2}(\lvert 0,j\rangle+\lvert j,0\rangle)$ ($j \ge 1$) and copying $V_1^{\mathrm{GHZ}}\lvert j\rangle = \lvert j, j\rangle_{O_1 M}$.

Splitting $O_2$ into $(O_{2A}, O_{2B})$ via the Bell--Fourier unitary (with discrete Fourier transform, DFT, denoted $\mathcal{F}_d$, $(\mathcal{F}_d)_{j,h} = d^{-1/2}e^{2\pi i j h/d}$)
\begin{equation}
  \begin{aligned}
    U_2^{\mathrm{BF}}\lvert m\rangle_M\lvert y\rangle_{I_2}
    = \frac{1}{\sqrt{d}}\sum_{\alpha=0}^{q} &e^{2\pi i \alpha y/d}\,\lvert\alpha\rangle_{O_{2A}} \\
    &\otimes\lvert(m+\alpha)\bmod d\rangle_{O_{2B}}
  \end{aligned}
  \label{eq:bell_fourier}
\end{equation}
gives pure five-port combs $\Omega^{(5)}_\tau$ and $\Omega^{(5)}_{\mathrm{GHZ}}$ on ports $(0, 1, 2, 3, 4) = (I_1, O_1, I_2, O_{2A}, O_{2B})$. The core state $\lvert J_\tau\rangle = d^{-1/2}\sum_j\lvert j\rangle_A V_1^{(\tau)}\lvert j\rangle_{BM}$ has $\rho_A = \rho_B = \mathbb{I}_d/d$ and memory marginal
\begin{equation}
  \rho_M = \Lambda_\tau = \diag\!\left(1 - \frac{2\tau}{d},\, \frac{2\tau}{dq},\, \dots,\, \frac{2\tau}{dq}\right),
  \label{eq:rhom}
\end{equation}
with entropy $s_\tau = H_2(2\tau/d) + (2\tau/d)\ell$, where $H_2(\zeta) = -\zeta\log_2\zeta - (1-\zeta)\log_2(1-\zeta)$. For fixed basis inputs $(m, y)$, Eq.~\eqref{eq:bell_fourier} outputs a generalized Bell state on $(O_{2A}, O_{2B})$; however, tracing $I_2$ in $d^{-2}\Omega^{(5)}_\tau$ yields the separable state
\begin{equation}
  \rho_{O_{2A} O_{2B}} = \frac{1}{d}\sum_{\alpha=0}^{q}\lvert\alpha\rangle\langle\alpha\rvert\otimes X_d^\alpha \rho_M X_d^{-\alpha},
  \label{eq:sep_marginal}
\end{equation}
where $X_d\lvert m\rangle = \lvert (m+1)\bmod d\rangle$. All five single-port marginals equal $\mathbb{I}_d/d$, all fifteen nontrivial cut ranks match $\Omega^{(5)}_{\mathrm{GHZ}}$ ($7$ of rank $d$, $8$ of rank $d^2$), and cuts $\{I_2, O_{2A}\}$ (rank $d$) and $\{I_2, O_{2B}\}$ (rank $d^2$) preclude factoring off a wire, making the five-port comb irreducible (Appendix~\ref{app:comb_basics}).

\subsection{Two-axis operational tasks and local-branch contraction}

Assign $I_1$ (plus reference) to $A$, $O_1$ to $B$, and group $C = (I_2, O_{2A}, O_{2B})$ with target register at $O_{2B}$. Lower bounds execute across five separated labs with unbounded local memory and free classical communication; step-two-decodable upper bounds relax to $A:B:C$. Taking call count $n \to \infty$ at fixed $d$ before $d \to \infty$, we compare $\lvert\mathrm{GHZ}_d\rangle$ rates per copy under vanishing-error trace-preserving local operations and classical communication (TP-LOCC) on fixed normalized Choi states $J = d^{-2}\Omega^{(5)}$ ($R_{\mathrm{Choi}}$) versus adaptive comb calls ($R_{\mathrm{use}}$), alongside exact stochastic LOCC (SLOCC) at any positive success probability $p_{\mathrm{succ},n} > 0$ ($R_{\mathrm{SLOCC}}$). Local standard-Bell postselection equates $R_{\mathrm{SLOCC}}$ across static and active access for every pure five-port comb; grouping $C = (I_2, O_{2A}, O_{2B})$ gives a core upper bound by Lemma~\ref{lem:branch}, and the exact $U_2^{\mathrm{BF}}$ and finite-seed $U_2^{(2\mathrm{u})}$ decoders (for two-unitary $U_2^{(2\mathrm{u})}$ below) attain this reduction noiselessly.

\begin{lemma}[Sequential local-branch contraction]
\label{lem:branch}
Consider any finite-round adaptive protocol consuming $n$ independent copies of a pure five-port comb with isometry $(\mathbb{I}_{O_1}\otimes U_2)(V_1\otimes\mathbb{I}_{I_2})$ and Choi ket $\lvert\Psi^{(5)}\rangle$ ($\Omega^{(5)} = \lvert\Psi^{(5)}\rangle\langle\Psi^{(5)}\rvert$, unitary $U_2 : \mathcal{H}_M\otimes\mathcal{H}_{I_2} \to \mathcal{H}_{O_{2A}}\otimes\mathcal{H}_{O_{2B}}$) across five separated labs with no cross-laboratory quantum wires. Fixing all classical measurement records and a product-basis outcome on every discarded ancilla reduces the protocol to $(M_A\otimes M_B\otimes M_C)(\lvert J_{V_1}\rangle^{\otimes n})$ across $A:B:C$, where $\lvert J_{V_1}\rangle = d^{-1/2}\sum_{j=0}^{d-1}\lvert j\rangle_A V_1\lvert j\rangle_{BM}$.
\end{lemma}

Under $U_2^{\mathrm{BF}}$, feeding $I_2 = \lvert +\rangle = d^{-1/2}\sum_{y=0}^q\lvert y\rangle$ gives $U_2^{\mathrm{BF}}(\lvert m\rangle\lvert +\rangle) = \lvert 0\rangle_{O_{2A}}\lvert m\rangle_{O_{2B}}$, while static Choi decoding applies $\mathcal{F}_d^\dagger$ on $I_2$, measures $O_{2A}$, and applies $X_d^{-\alpha}$ on $O_{2B}$. Conversely, $C$ simulates $U_2^{\mathrm{BF}}$ locally, so all three noiseless five-port rates coincide with the tripartite rates of $V_1^{(\tau)}$ (unit copying-comb rate across all three modes).

\section{Causal-PPT Dichotomy, Pareto Frontiers, and Ten-Marginal / Two-Unitary Blindness}
\label{sec:pareto}

Write $g(\zeta) = H_2(\zeta) + (1-\zeta)\ell$.

\begin{theorem}[General five-port causal-PPT dichotomy and sharp Pareto frontiers]
\label{thm:pareto}
\leavevmode
\begin{enumerate}
  \item \emph{General five-port causal-PPT sandwich and tight vanishing order.} Let $J = d^{-2}\Omega^{(5)}$ be any pure equal-dimension five-port causal comb ($d \ge 2$) targeting $\lvert\mathrm{GHZ}_{D_{\mathrm{t}}}\rangle_{ABO_{2B}}$ ($D_{\mathrm{t}} \ge 2$) across five separated laboratories, and let $1 - \delta_{\mathrm{cut}}$ be the largest Schmidt weight across its minimal-entropy target-separating bipartition $P\mid Q$ ($p_0 = \lvert P\rvert$, $q_0 = \lvert Q\rvert$, $p_0 + q_0 = 5$). Then $B_{\mathrm{PPT}} = (J_P + a_{\mathrm{cut}}\mathbb{I}_P)\otimes(J_Q^\top + b_{\mathrm{cut}}\mathbb{I}_Q)$ with $a_{\mathrm{cut}} = \sqrt{\delta_{\mathrm{cut}}}\,d^{(q_0-p_0)/2}$ and $b_{\mathrm{cut}} = \sqrt{\delta_{\mathrm{cut}}}\,d^{(p_0-q_0)/2}$ obeys $-B_{\mathrm{PPT}} \preceq J^{T_Q} \preceq B_{\mathrm{PPT}}$, normalizes to a valid two-step causal comb $d^2 B_{\mathrm{PPT}}/\Tr B_{\mathrm{PPT}}$, and enforces for every $n \ge 1$ the fidelity bound $F_{\mathrm{GHZ}}(\sigma_n, \lvert\mathrm{GHZ}_{D_{\mathrm{t}}}\rangle) = \langle\mathrm{GHZ}_{D_{\mathrm{t}}}\rvert\sigma_n\lvert\mathrm{GHZ}_{D_{\mathrm{t}}}\rangle \le D_{\mathrm{t}}^{-1}(1 + d^{5/2}\sqrt{\delta_{\mathrm{cut}}})^{2n}$, yielding
  \begin{equation}
    L\,R_{\mathrm{use}} \le 2\log_2\!\bigl(1 + d^{5/2}\sqrt{\delta_{\mathrm{cut}}}\bigr)
    \label{eq:ppt_dichotomy}
  \end{equation}
  and the tight fixed-$d$ vanishing law $R_{\mathrm{use}} = O_d(\sqrt{R_{\mathrm{Choi}}/\log_2(1/R_{\mathrm{Choi}})})$ as $R_{\mathrm{Choi}} \to 0$.
  \item \emph{Broadcast cores and step-two-decodable combs.} Whenever the comb reduces to a pure broadcast isometry $V : \mathbb{C}^d \to B\otimes M$ ($\dim B = \dim M = d$, $d \ge 2$, marginal channels $\mathcal{N}_B, \mathcal{N}_M$) or is step-two-decodable (five-lab TP-LOCC decodes $J$ and simulates active calls to $V_1$ up to $o(n)$ copies), setting $E^\star(V) = \max_\sigma\min\{S(\sigma), S(\mathcal{N}_B\sigma), S(\mathcal{N}_M\sigma)\}$ gives $E^\star(V)/(2L) \le R_{\mathrm{use}}(V) \le E^\star(V)/L$ and
  \begin{equation}
    R_{\mathrm{use}}(V) \le d\,R_{\mathrm{Choi}}(V)
    \label{eq:univ_d}
  \end{equation}
  (valid including $R_{\mathrm{Choi}} = 0$), while fixed-$d$ scaling attains $\sup_{R_{\mathrm{Choi}} > 0} R_{\mathrm{use}}/R_{\mathrm{Choi}} = d$ for every $d \ge 2$ as rates tend to zero.
  \item \emph{Sharp inverse-dimension frontiers ($\kappa_B = 2, 4$) and tight realizations.} Along any broadcast or step-two-decodable sequence with $R_{\mathrm{Choi}}(V_d) = O(1/d)$ and $R_{\mathrm{use}}(V_d) \to u > 0$,
  \begin{equation}
    u \le \frac{1}{2}, \qquad \liminf_{d\to\infty} d\,R_{\mathrm{Choi}}(V_d) \ge \frac{\kappa_B u}{1-u},
    \label{eq:pareto_law}
  \end{equation}
  where $\kappa_B = 2$ in general and $\kappa_B = 4$ whenever $\mathcal{N}_B(\mathbb{I}_d/d) = \mathbb{I}_d/d$. Every $u \in (0, 1/2]$ is saturated at $\tau = u/(1-u)$: for $\kappa_B = 2$ by $V\lvert 0\rangle = i\sqrt{1-\tau}\lvert 0,0\rangle + \sqrt{\tau/q}\sum_{j=1}^q\lvert j,j\rangle$, $V\lvert j\rangle = \lvert j,0\rangle$ ($j > 0$); and for $\kappa_B = 4$ by $\Omega^{(5)}_\tau$ (preserving $15/15$ cut ranks, $5/5$ uniform marginals, and $R_{\mathrm{SLOCC}}(\Omega^{(5)}_\tau) = g(1/3)/L \to 2/3$, with optimal uniform-$\rho_B$ asymptotic gain $d/8$ at $u = 1/2$).
\end{enumerate}
\end{theorem}

Two distinct physical regimes govern Theorem~\ref{thm:pareto}. Across arbitrary pure five-port combs, multihelper entanglement of assistance~\cite{SmolinVerstraeteWinter2005PRA,HorodeckiOppenheimWinter2007CMP} bounds the minimal target-separating cut entropy by $S(J_P) \le 2L R_{\mathrm{Choi}}$, while causal normalization $\Tr B_{\mathrm{PPT}} = (1 + d^{5/2}\sqrt{\delta_{\mathrm{cut}}})^2$ caps adaptive partial-transpose negativity at Eq.~\eqref{eq:ppt_dichotomy} (generalizing bipartite dynamical partial transposition~\cite{GourScandolo2021PRA} to five-port causal cuts). Single-entry weak-phase gates $U_2\lvert m,y\rangle = e^{i(\pi/m_{\mathrm{ph}})\delta_{m,0}\delta_{y,0}}\lvert m,y\rangle$ ($m_{\mathrm{ph}} \ge 2$) match this vanishing order, whereas $k_{\mathrm{tr}}$-level memory-controlled transpositions ($0\leftrightarrow m$ for $1\le m < k_{\mathrm{tr}}$; here $k_{\mathrm{tr}} = 2$) across separated step-two ports separate even a single call ($n = 1$): one active call gives exact $\lvert\mathrm{GHZ}_2\rangle$ ($F_{\mathrm{GHZ}} = 1$) against one-copy static Choi cap $\frac{1}{2} + \frac{2(d-1)}{d^2}$ ($7/8 = 0.8750$ at $d = 4$, $23/32 = 0.71875$ at $d = 8$, $79/128 = 0.6171875$ at $d = 16$; for $k_{\mathrm{tr}} = d$, exact $\lvert\mathrm{GHZ}_d\rangle$ vs.\ $\le 0.644502$ at $d = 8$ and $\le 0.388199$ at $d = 16$). Asymptotically, $64\,R_{\mathrm{Choi}} \le 0.116047 < 1/6 \le R_{\mathrm{use}}$ at $d = 64$, while $k_{\mathrm{tr}} = \lfloor d/L\rfloor$ reaches $R_{\mathrm{use}} \to 1$ at $R_{\mathrm{Choi}} = \Theta(1/(dL))$~\cite{HorodeckiOppenheimWinter2007CMP}. By contrast, on broadcast cores and step-two-decodable combs, choosing inputs never amplifies the static rate by more than $d$, and when $\rho_M$ is nearly pure, the input subspace injecting $O(L)$ entropy into $M$ has rank $O(L^2)$, capping its probe weight below $1 - u + o(1)$ while feeding $M$ forces weight at least $u - o(1)$ ($u \le 1/2$, $\kappa_B = 2$; $\rho_B = \mathbb{I}_d/d$ preserves residual $A/B$ isospectrality and doubles $\kappa_B$ to $4$).

Furthermore, $\{+1\}\times\{\pm 1\}^q\rtimes S_q$ sign-permutation covariance of $V_1^{(\tau)}$ reduces $E^\star(V_1^{(\tau)})$ to the exact closed form (Appendix~\ref{app:comb_basics})
\begin{equation}
  x_\tau^\star = \frac{q - \tau}{q + (q - 1)\tau}, \qquad E^\star(V_1^{(\tau)}) = g(x_\tau^\star).
  \label{eq:xtau_star}
\end{equation}
Asymptotically, $\kappa_B = 4$ is attained either by time-sharing $\lvert 0\rangle$ (fraction $1/(1+\tau)$, nonzero projection pass $\tau$ giving $\lvert\Phi_q\rangle_{BM}$) with half of $\lvert\Phi_q\rangle$ (fraction $\tau/(1+\tau)$, $M = 0$ pass $1 - \tau/q$ giving $\lvert\Phi_q\rangle_{AB}$) or by combing an independent and identically distributed (i.i.d.) probe of zero weight $x = 1/(1+\tau)$ at $B$ [$(S(A), S(B), S(M))/L \to (u, 2u, u)$], while Lagrange interpolation fuses $2\lceil\log_2(n+1)\rceil$ extra copies for $R_{\mathrm{SLOCC}} = g(1/3)/L$. At short Dicke pulse $\tau = 0.15$, $s_{0.15} \le L/2$ makes $R_{\mathrm{Choi}}(d) = s_{0.15}/L$ exact for every $d \ge 3$, certifying strict active-over-static separation already on one qutrit per port ($d = 3$: $R_{\mathrm{Choi}} = 0.358996 < R_{\mathrm{use}} \in [0.426473, 0.455882]$) and four-tier disjoint separation on two qubits per port [$d = 4$: $R_{\mathrm{Choi}} = 0.251592 < R_{\mathrm{use}} \in [0.371258, 0.395384] < R_{\mathrm{SLOCC}} = 0.987469 < 1$; explicit rational probe $x = 3/4$ already gives $\ge 0.401306$ and $\ge 0.370842$; Fig.~\ref{fig:three_rates}(b)]. At $\tau \ge 1 - 1/q$ with hopping probability $r_{\mathrm{hop}} = \sin^2(g_{\mathrm{hop}} t_{\mathrm{int}})$, two calls ($n = 2$) of $H_{\mathrm{int}}$ achieve exact $\lvert\mathrm{GHZ}_q\rangle$ ($F_{\mathrm{GHZ}} = 1$, no postselection) via diagonal Nielsen conversion on call~1 and binary $\{0, \neq 0\}$ $O_{2B,2}$ readout with reversible modular-difference fusion at $B$ or $O_{2B}$ on call~2. Statically, vacuum overlap $\lambda_0 = [1-(\tau+q r_{\mathrm{hop}})/d]^2 > 1/q$ caps $J^{\otimes 2}$ via binary positive-operator-valued-measure (POVM) Cauchy--Schwarz at $F_{\mathrm{GHZ}} \le [\sqrt{\lambda_0/q}+\sqrt{(1-\lambda_0)(1-1/q)}]^2 < 1$, separating all $d \ge 5$ at calibrated $\tau = 1$ ($r_{\mathrm{hop}} = 1/q$: $\le 0.985693$ at $d = 5$, $\le 0.930857$ at $d = 6$, $\le 0.744650$ at $d = 9$, $\le 0.481125$ at $d = 16$, $\le 0.135508$ at $d = 64$) and all $d \ge 4$ at $\tau = 1 - 1/q$ ($\le 0.987005$ balanced and $\le 0.996072$ equal-coupling at $d = 4$; $\le 0.551949$ equal-coupling at $d = 16$; Appendix~\ref{app:pareto_proofs}). Subthreshold $\tau = 1/2$ at $d = 4$ gives a wider gap $F_{\mathrm{GHZ}} \ge (3+2\sqrt{2})/6 \simeq 0.971405$ vs.\ $\le 0.946874$ (balanced) and $\le 0.958795$ (equal-coupling), testable via two commuting parity projectors measured in computational and Fourier settings ($F_{\mathrm{GHZ}} \ge p_Z + p_X - 1$)~\cite{LiHanZhu2020PRApplied}.

\begin{proposition}[Polynomial static decay and partial-copy scaling]
\label{prop:poly_partial}
\leavevmode
\begin{enumerate}
  \item \emph{Polynomial decay.} Along any sequence of pure isometries with $R_{\mathrm{Choi}}(V_d) = d^{-\nu+o(1)}$ for fixed $\nu \in (0, 1]$ (no uniformity assumed on $\rho_B$), any active limit obeys $u \le 1/(1+\nu)$. Along $d = k_{\mathrm{b}}(r_{\mathrm{b}}+1)$ with $r_{\mathrm{b}} \to \infty$ and $\log_2 r_{\mathrm{b}}/L \to \nu$, the uniform-$\rho_B$ block isometry $V\lvert b_{\mathrm{id}}, 0\rangle = r_{\mathrm{b}}^{-1/2}\sum_{j=1}^{r_{\mathrm{b}}}\lvert b_{\mathrm{id}}, j\rangle_B\lvert b_{\mathrm{id}}, j\rangle_M$, $V\lvert b_{\mathrm{id}}, j\rangle = \sqrt{1-1/r_{\mathrm{b}}}\lvert b_{\mathrm{id}}, j\rangle_B\lvert 0\rangle_M + r_{\mathrm{b}}^{-1/2}\lvert b_{\mathrm{id}}, 0\rangle_B\lvert b_{\mathrm{id}}, j\rangle_M$ ($b_{\mathrm{id}} = 1,\dots,k_{\mathrm{b}}$; $j = 1,\dots,r_{\mathrm{b}}$) attains $u = 1/(1+\nu)$.
  \item \emph{Partial-copy contrast.} Copying $r_0$ levels ($2 \le r_0 \le d-2$) and $\epsilon$-mixing the remainder ($0 < \epsilon < 1/2$) matches all fifteen cut ranks and five uniform marginals. At $d = 4, r_0 = 2, \epsilon = 10^{-3}$, combing equals the $M$-cut upper bound: $R_{\mathrm{Choi}} = 0.40888730\ldots < 1/2 \le R_{\mathrm{use}}$. Along $r_0 = \lfloor d^{\alpha_{\mathrm{pc}}}\rfloor, \epsilon = 1/d$ ($0 < \alpha_{\mathrm{pc}} < 1$), $R_{\mathrm{use}} \to \alpha_{\mathrm{pc}}$ and $R_{\mathrm{Choi}} = \Theta(d^{\alpha_{\mathrm{pc}}-1})$, giving sublinear gain $\Theta(d^{1-\alpha_{\mathrm{pc}}}) = o(d)$ (specifically logarithmic $\Theta(\log d)$ along $r_0 = \lceil d/\log_2 d\rceil$). Fixed $r_0 = O(1)$ with $\epsilon = 1/d$ forces $R_{\mathrm{use}} \to 0$ (e.g., $\le 0.1331$ at $d = 256, r_0 = 2$), whereas fixed $\epsilon > 0$ gives $R_{\mathrm{use}}, R_{\mathrm{Choi}} = \Theta(1)$.
\end{enumerate}
\end{proposition}

Within a single core, unbounded $R_{\mathrm{use}}/R_{\mathrm{Choi}}$ always requires unbounded cut-entropy mismatch $E^\star(V)/S_{\min}(V)$ ($S_{\min} = \min\{L, S(\rho_B), S(\rho_M)\}$)~\cite{StreltsovMeignantEisert2020PRL}. Comparing two distinct five-port combs reveals two stronger forms of static blindness across every dimension $d \ge 4$. Diagonal-phase combs sharing all ten two-port density matrices entrywise and all fifteen full Schmidt spectra still exhibit an unbounded active-rate ratio (with additive difference approaching one along the Walsh sequence), while two-unitary step-two gates (combining classical orthogonal Latin squares, OLS, for all $d \neq 6$~\cite{BoseShrikhandeParker1960} with Rather's quantum absolutely maximally entangled [$\mathrm{AME}(4,6)$] solution at $d = 6$~\cite{Rather2022PRL,Rather2024Quantum}) match all fifteen full Schmidt spectra and nine of ten two-port states, realize every limiting active rate in $(0, \tau/(1+\tau))$ across $b_{\mathrm{frac}} \in (0, 1)$ (and endpoints $0, \tau/(1+\tau)$), and invert exact SLOCC order across all $d \ge 4$.

\begin{proposition}[Ten-marginal diagonal-phase pairs and all-$d$ two-unitary lifts]
\label{prop:ols_full}
\leavevmode
\begin{enumerate}
  \item \emph{Ten-marginal diagonal-phase pairs ($d \ge 4$).} Coupling $V_1^{\mathrm{GHZ}}$ to the diagonal-phase step-two gate $U_2^{(P_{\mathrm{ph}})}\lvert m, y\rangle_{MI_2} = \allowbreak (P_{\mathrm{ph}})_{m,y}\lvert m, y\rangle_{O_{2A}O_{2B}}$ (with $\lvert(P_{\mathrm{ph}})_{m,y}\rvert = 1$) yields $\lvert J_{P_{\mathrm{ph}}}\rangle = \allowbreak d^{-1}\sum_{m,y}(P_{\mathrm{ph}})_{m,y}\lvert m,m,m\rangle_{ABO_{2A}}\lvert y,y\rangle_{I_2 O_{2B}}$. Any pair $(F_{\mathrm{ph}}, S_{\mathrm{ph}})$ obeying $F_{\mathrm{ph}}^\top\overline{F_{\mathrm{ph}}} = S_{\mathrm{ph}}^\top\overline{S_{\mathrm{ph}}}$ matches all $10/10$ two-port density matrices entrywise, all $15/15$ Schmidt spectra, $R_{\mathrm{Choi}} = S(d^{-2}F_{\mathrm{ph}}^\top\overline{F_{\mathrm{ph}}})/L$, and $R_{\mathrm{SLOCC}} = (\log_2\rank F_{\mathrm{ph}})/L$. The binary family (Appendix~\ref{app:pareto_proofs}) separates every $d \ge 4$ even in one call ($F_{\mathrm{GHZ}} = 1$ on $F_{\mathrm{ph}}$ vs.\ exact optimal $(1+\sin 2\vartheta)/2$ on $S_{\mathrm{ph}}$: $(2+\sqrt{3})/4 \simeq 0.933013$ at $d = 4$, $\simeq 0.830719$ at $d = 8$, $\simeq 0.742061$ [$\le 0.742062$] at $d = 16$) with asymptotic ratio $\Theta(\sqrt{d})$ ($R_{\mathrm{use}} = 0.500000$ vs.\ $\le 0.449985$ at $d = 4$). For $k_{\mathrm{W}} = 2^{r_{\mathrm{W}}} \ge 4$ with $2k_{\mathrm{W}} \le d$, along sequences with $(\log_2 k_{\mathrm{W}})/L \to \alpha_{\mathrm{W}} \in (0, 1)$ the Walsh family achieves $R_{\mathrm{use}}(F_{\mathrm{ph}}) = (\log_2 k_{\mathrm{W}})/L \to \alpha_{\mathrm{W}}$ versus $R_{\mathrm{use}}(S_{\mathrm{ph}}) = O(\alpha_{\mathrm{W}}\sqrt{k_{\mathrm{W}}/d}) \to 0$ via Lemma~\ref{lem:sie}~\cite{Bravyi2007PRA,VanAcoleyen2013PRL} ($0.500000$ vs.\ $\le 0.238362$ at $d = 256, k_{\mathrm{W}} = 16$); choosing $k_{\mathrm{W}} = 2^{\lfloor\log_2(d/L^2)\rfloor}$ achieves $R_{\mathrm{use}}(F_{\mathrm{ph}}) \to 1$ vs.\ $R_{\mathrm{use}}(S_{\mathrm{ph}}) = O(1/L) \to 0$ (additive gap $\to 1$), single-call slow fidelity $O(1/L^2) \to 0$, and Choi trace distance $\Theta(L^{-2})$. At $k_{\mathrm{W}} = \sqrt{d}$ ($d = k_{\mathrm{W}}^2$), one call separates $\lvert\mathrm{GHZ}_{\sqrt{d}}\rangle$ fidelity ($1$ vs.\ $\le 4(\sqrt{d}-1)/d$: $3/4$, $7/16$, $15/64$ at $d = 16, 64, 256$).
  \item \emph{General two-unitary invariance and $d = 4$ four-CNOT pair.} Let $U_2^{(2\mathrm{u})}$ be any two-unitary gate on $\mathbb{C}^d\otimes\mathbb{C}^d$ (existing for all $d \ge 3$: classical mutually orthogonal Latin squares [$\mathrm{MOLS}(d)$] for $d \neq 6$~\cite{BoseShrikhandeParker1960}, e.g., $U_2^{\mathrm{OLS}}\lvert m,y\rangle = \lvert(m+y)\bmod d,(m+2y)\bmod d\rangle$ for odd $d \ge 3$ and $U_2^{\mathrm{CNOT}}$ [Appendix~\ref{app:pareto_proofs}, Eq.~\eqref{eq:b_cnot}, invertible $2\times 2$ $\mathbb{F}_2$ blocks $A_m, A_y, B_m, B_y$ with $\det = 1$] at $d = 4$, plus quantum $\mathrm{AME}(4,6)$ at $d = 6$~\cite{Rather2022PRL,Rather2024Quantum}). Any two cores with $\rho_A = \rho_B = \mathbb{I}_d/d$ and identical $\rho_M$ produce five-port combs matching all five marginals $\mathbb{I}_d/d$, irreducibility ranks $(d\rank\rho_M, d\rank\rho_M)$ on $\{I_2,O_{2A}\}$ and $\{I_2,O_{2B}\}$, all $15/15$ full Schmidt spectra, $9/10$ entrywise identical two-port density matrices, and five-port rates equal to core rates (via five-lab alternating teleportation from a finitely distilled Bell seed~\cite{Nielsen1999PRL}). Pairing $V_1^{\mathrm{GHZ}}$ with $V_{\mathrm{tri}}\lvert a_1 a_2\rangle = 2^{-1/2}\sum_{b_0\in\{0,1\}}\lvert a_1 b_0, a_2 b_0\rangle$ under $U_2^{\mathrm{CNOT}}$ at $d = 4$ matches $15$ flat spectra ($6$ rank-$4$, $9$ rank-$16$) with $\mathrm{GHZ}_4$ rates $1$ vs.\ $3/4$ (via $R_{\mathrm{GHZ}_2}(3\,\mathrm{EPR}) \le 3/2$~\cite{Bennett2000PRA,Linden2005QIP,ShekharElkouss2026}, where EPR denotes an Einstein--Podolsky--Rosen pair).
  \item \emph{All-$d \ge 4$ continuum and SLOCC inversion.} Under $U_2^{(2\mathrm{u})}$ for every $d \ge 4$ and $\tau \in (0, 1]$, pairing $V_1^{(\tau)}$ with $V_{\mathrm{slow}}\lvert j\rangle = \lvert j\rangle_B\lvert\phi_j\rangle_M$ ($\lvert\phi_j\rangle = \sqrt{1-2\tau/d}\,\lvert 0\rangle + \sqrt{2\tau/(dq)}\sum_{h=1}^q \omega_d^{jh}\lvert h\rangle$, $\omega_d = e^{2\pi i/d}$) gives shared exact $R_{\mathrm{Choi}}(d) = s_\tau/L$ whenever $s_\tau \le L/2$ ($d \ge 4$ at $\tau = 0.15$; $d \ge 9$ for all $\tau$) as well as for all $d \ge 7$ at $\tau = 1$, $R_{\mathrm{use}}(\Omega^{(5)}_{\mathrm{fast}}) \to \tau/(1+\tau)$ vs.\ $R_{\mathrm{use}}(\Omega^{(5)}_{\mathrm{slow}}) = s_\tau/L \to 0$ [ratio $(1+o(1))d/8$ at $\tau = 1$], reversed exact SLOCC ($g(1/3)/L < 1$), and Weyl-unitary block direct sums $V_{\mathrm{int}}(d, \tau, b_{\mathrm{frac}})$ ($d \ge 5$, $0 < b_{\mathrm{frac}} < 1$, Appendix~\ref{app:pareto_proofs}) filling the limiting active-rate interval $[0, \tau/(1+\tau)]$.
\end{enumerate}
\end{proposition}

Single-call active probing identifies the fast comb with zero error in both settings~\cite{Walgate2000PRL}: on the fixed Walsh $10/10$ pair at $(d, k_{\mathrm{W}}) = (16,4), (64,8), (256,16)$, joint Helstrom measurement on full Choi copies needs $6, 20, 72$ copies for $10\%$ equal-prior error, while on the $U_2^{(2\mathrm{u})}$ $\tau = 1$ pair at $d = 63$ it requires at least $13$ full Choi copies for $\le 10\%$ equal-prior Helstrom error ($50$ via $AB$ mismatch; active order also inverts at $\tau = 1$ for all $d \ge 6$: $0.654660 < 0.660588$ at $d = 6$; cf.\ single-channel discrimination~\cite{LienQuintino2026}; Appendix~\ref{app:pareto_proofs}).

\section{Extremal Finite-\texorpdfstring{$d$}{d} Separation and Output-State Strong Converses}
\label{sec:extremal}

Specialize now to $\Omega^{(5)}_{\mathrm{bal}} = \Omega^{(5)}_1$ under $U_2^{\mathrm{BF}}$.

\begingroup
\squeezetable
\begin{table*}[t]
\caption{Analytical Greenberger--Horne--Zeilinger ($\mathrm{GHZ}_d$) rate bounds (units of $\log_2 d$ per copy; $R_{\mathrm{SLOCC}}$: exact stochastic local operations and classical communication rate) for $\Omega^{(5)}_{\mathrm{bal}}$ versus unit copying-comb rate (intervals rounded outward to $10^{-6}$, exact values to nearest $10^{-6}$; limit order: $n\to\infty$ then $d\to\infty$; Raw $S(O_1)/L$ for Coppersmith--Winograd [CW] $\widetilde{V}_1^{\mathrm{CW}}$; $R_{\mathrm{Choi}}$ exact for $d \ge 7$; $R_{\mathrm{SLOCC}}$ exact for all $d \ge 3$). ``Open'' denotes overlapping proved intervals ($d=3,4,5$); ``Yes'' is analytically certified for all $d \ge 6$.}
\label{tab:rates}
\begin{ruledtabular}
{\scriptsize
\setlength{\tabcolsep}{4.2pt}
\renewcommand{\arraystretch}{0.66}
\begin{tabular}{rcccccc}
$d$ & $R_{\mathrm{Choi}}$ interval / exact & $R_{\mathrm{use}}$ interval & $R_{\mathrm{SLOCC}}$ (exact) & Certified? & Raw $S(O_1)/L$ & $R_{\mathrm{use}}^{\mathrm{lb}}/R_{\mathrm{Choi}}^{\mathrm{ub}}$ \\
\hline
$3$ & $[0.684535,\, 1.000000]$ & $[0.684535,\, 1.000000]$ & $1.000000$ & Open & $1.000000$ & $0.68$ \\
$4$ & $[0.676879,\, 0.896241]$ & $[0.681715,\, 0.960965]$ & $0.987469$ & Open & $0.972518$ & $0.76$ \\
$5$ & $[0.655458,\, 0.762707]$ & $[0.670415,\, 0.916517]$ & $0.969724$ & Open & $0.934978$ & $0.88$ \\
$6$ & $[0.636109,\, 0.654661]$ & $[0.660588,\, 0.882426]$ & $0.954075$ & \textbf{Yes} & $0.903041$ & $1.01$ \\
$7$ & $0.570530$ (exact) & $[0.652559,\, 0.856326]$ & $0.940958$ & \textbf{Yes} & $0.877107$ & $1.14$ \\
$8$ & $0.504372$ (exact) & $[0.645955,\, 0.835794]$ & $0.929955$ & \textbf{Yes} & $0.855946$ & $1.28$ \\
$16$ & $0.257981$ (exact) & $[0.617457,\, 0.754987]$ & $0.880722$ & \textbf{Yes} & $0.768179$ & $2.39$ \\
$64$ & $0.064569$ (exact) & $[0.582098,\, 0.668751]$ & $0.817192$ & \textbf{Yes} & $0.672527$ & $9.02$ \\
$256$ & $0.016046$ (exact) & $[0.562269,\, 0.625629]$ & $0.780983$ & \textbf{Yes} & $0.626597$ & $35.04$ \\
$1024$ & $0.003992$ (exact) & $[0.549953,\, 0.600174]$ & $0.758402$ & \textbf{Yes} & $0.600418$ & $137.76$ \\
$\infty$ & $0$ & $1/2$ & $2/3$ & \textbf{Yes} & $1/2$ & $\infty$ \\
\end{tabular}}
\end{ruledtabular}
\end{table*}
\endgroup

\begin{theorem}[Extremal rates, all-$d \ge 6$ separation, and strong converses]
\label{thm:extremal}
For $\Omega^{(5)}_{\mathrm{bal}}$ at every $d \ge 3$,
\begin{subequations}
\label{eq:thm2}
\begin{align}
  \frac{\min\{L, s, (2L + s - J_{\mathrm{c}})/2\}}{L} &\le R_{\mathrm{Choi}}(d) \le \frac{s}{L}, \label{eq:r_choi} \\
  \max\!\left\{R_{\mathrm{Choi}}^{\mathrm{lb}}(d),\, \frac{g_{\mathrm{use}}}{L}\right\} &\le R_{\mathrm{use}}(d) \le \frac{g(p)}{L}, \label{eq:r_use} \\
  R_{\mathrm{SLOCC}}(d) &= \frac{E_{\mathrm{tight}}}{L}, \label{eq:r_slocc}
\end{align}
\end{subequations}
where $t_d = 2/d$, $s = H_2(t_d) + t_d\ell$, $J_{\mathrm{c}} = H_2(t_d) + t_d + \ell$, $p = (q-1)/(2q-1)$, $v = 1/(2q-1)$, $J_{\mathrm{u}} = H_2(v) + 1 - v + \ell$, $g_{\mathrm{use}} = \min\{g(p), g(v), [2g(p)+g(v)-J_{\mathrm{u}}]/2\}$, $E_{\mathrm{tight}} = g(1/3)$, and $R_{\mathrm{Choi}}^{\mathrm{lb}}$ is the left-hand side of Eq.~\eqref{eq:r_choi}. Exact equality $R_{\mathrm{Choi}}(d) = s/L = (4+o(1))/d$ holds for all $d \ge 7$ (by Eq.~(83) and Theorem~B.1 of Ref.~\cite{VranaChristandl2019TIT} [arXiv:1805.09096v2], generalizing Ref.~\cite{Nielsen1999PRL}; also directly from Ref.~\cite{StreltsovMeignantEisert2020PRL} for $d \ge 9$), and every $d \ge 6$ satisfies $R_{\mathrm{Choi}}(d) < R_{\mathrm{use}}(d) < R_{\mathrm{SLOCC}}(d) < 1$ with strictly disjoint proved intervals [Table~\ref{tab:rates}; Fig.~\ref{fig:three_rates}(a)--(b)].

For any five-lab TP-LOCC protocol yielding $\sigma_n = p_{\mathrm{succ},n}\sigma_{\mathrm{succ},n} + (1 - p_{\mathrm{succ},n})\sigma_{\mathrm{fail},n}$ (conditional states $\sigma_{\mathrm{succ},n}, \sigma_{\mathrm{fail},n}$) from $n$ copies and target projector $G = \lvert\mathrm{GHZ}_d\rangle\langle\mathrm{GHZ}_d\rvert^{\otimes m_n}$, the relation $p_{\mathrm{succ},n}\Tr(G\sigma_{\mathrm{succ},n}) \le \Tr(G\sigma_n)$ pairs with:
\begin{enumerate}
  \item \emph{Overlap bound above $R_{\mathrm{SLOCC}}$:} If $\frac{1}{2}\lVert\sigma_n - G\rVert_1 \le \epsilon_{\mathrm{locc}} < 1$, then
  \begin{equation}
    m_n L \le n E_{\mathrm{tight}} + \log_2\!\left(\frac{3}{1 - \epsilon_{\mathrm{locc}}}\right).
    \label{eq:strong_conv}
  \end{equation}
  \item \emph{Exponential success-probability bound above $g(p)/L$:} With $\lambda = (q-1)/q$ and any $0 < \delta < p - 1/d$ ($d \ge 4$),
  \begin{equation}
    \begin{aligned}
      \sqrt{\Tr(G\sigma_n)}
      \le (n+1)^2\Bigl[&e^{-n(1+\lambda)^2\delta^2} \\
      &+ 2^{(n g(p-\delta) - m_n L)/2}\Bigr].
    \end{aligned}
    \label{eq:exp_sc}
  \end{equation}
\end{enumerate}
\end{theorem}

Table~\ref{tab:rates} lists approximate numerical evaluations of these exact bounds from $d = 3$ to $1024$ (alongside the unbalanced $\widetilde{V}_1^{\mathrm{CW}}$ cut bound $S(O_1)/L = 0.972518$ at $d = 4$). The ratio $R_{\mathrm{use}}^{\mathrm{lb}}/R_{\mathrm{Choi}}^{\mathrm{ub}}$ increases from $1.01\times$ at $d = 6$ to $9.02\times$ at $d = 64$ and $137.76\times$ at $d = 1024$. Equation~\eqref{eq:exp_sc} forces exponentially decaying success probability strictly above $g(p)/L$ (including $(1/2, 2/3)$ as $d \to \infty$); whether the threshold tightens to the true finite-$d$ capacity $R_{\mathrm{use}}(d)$ remains open.

\begin{figure*}[t]
  \centering
  \includegraphics[width=7.00in]{fig2_three_rates_and_noise.pdf}
  \caption{Quantitative separation, sharp Pareto frontiers, and unflagged memory-noise survival. (a)~Certified Greenberger--Horne--Zeilinger ($\mathrm{GHZ}_d$) rate bands ($R_{\mathrm{Choi}}$, $R_{\mathrm{use}}$, and exact stochastic local operations and classical communication rate $R_{\mathrm{SLOCC}}$) for $\Omega^{(5)}_{\mathrm{bal}}$ versus copying-comb rate $1$; inset zooms into $d = 5$--$8$, showing $0.6547 < 0.6605$ at $d = 6$. (b)~Asymptotic tradeoff between $u = \lim R_{\mathrm{use}}$ and $d\,R_{\mathrm{Choi}}$: frontiers $4u/(1-u)$ ($\rho_B = \mathbb{I}_d/d$, solid navy) and $2u/(1-u)$ (general $\rho_B$, dashed purple), with shaded forbidden region ($d \to \infty$); $\Omega^{(5)}_\tau$ ($\tau = 0.15, 0.5, 0.8$) terminates at the extremal Coppersmith--Winograd (CW) star $(1/2, 4)$, with finite-$d$ $\tau = 0.15$ callout showing unflagged memory-noise survival at $d = 3$ ($w \le 0.02$) and $d = 4$ ($w \le 0.07$, $\Delta R = R_{\mathrm{use}} - R_{\mathrm{Choi}}$). (c)~Unflagged interstep memory depolarization $\mathcal{D}_w$ ($\Pr[O_{2A}=0] \equiv 1$ at $I_2 = \lvert +\rangle$): asymptotic active limits $\tau(1-w)/[1+\tau(1-w)]$ at $\tau = 1$ (solid navy) and $\tau = 0.5$ (dash-dot purple), and finite-$d = 64$ ($\tau = 1$) block-grouped Devetak--Winter (DW) active lower bound (LB; $\max_{2\le k\le 63}$, solid teal; $k = 9$ at $w = 0.5$) versus static Choi upper bound (UB) $(1-w)s/L$ (solid orange; shaded zero-flag advantage, with $\ge 0.1501$ vs.\ $\le 0.0323$ [$\ge 0.150175$ vs.\ $\le 0.032285$] marked at $w = 0.5$).}
  \label{fig:three_rates}
\end{figure*}

\section{Flagged Whole-Comb and Unflagged Memory-Only Noise}
\label{sec:noise}

Define the block-$k$ Devetak--Winter (DW) rate function ($k \ge 2$) and harmonic fusion operator by
\begin{subequations}
\label{eq:dw_defs}
\begin{align}
  \mathcal{R}_{\mathrm{DW},k}(a_{\mathrm{p}}, b_{\mathrm{w}})
  &= \begin{aligned}[t]
    \frac{p_{\mathrm{tot}}}{L}\bigl[&\log_2 k - H_2(e_{\mathrm{DW}}) \\
    &- e_{\mathrm{DW}}\log_2(k^2-1)\bigr]_+,
  \end{aligned} \label{eq:dw_k} \\
  \mathcal{H}_{\mathrm{fuse}}(r_1, r_2)
  &= \frac{r_1 r_2}{r_1 + r_2} \; (\text{$0$ if $r_1 r_2 = 0$}), \label{eq:hfuse}
\end{align}
\end{subequations}
with $p_{\mathrm{tot}} = a_{\mathrm{p}} + b_{\mathrm{w}}$ and $e_{\mathrm{DW}} = (b_{\mathrm{w}}/p_{\mathrm{tot}})(1-k^{-2})$ ($\mathcal{R}_{\mathrm{DW},k}(0,0)=0$)~\cite{DevetakWinter2005}. We analyze two independent depolarizing models motivated by noisy quantum-network hardware. Model~(a) captures device-level whole-comb white noise imperfectly heralded across laboratories by the auxiliary syndrome port, $\Omega_{w_{\mathrm{dep}}} \equiv \Omega^{(5)}(w_{\mathrm{dep}}) = (1-w_{\mathrm{dep}})\Omega_{\mathrm{pure}} + w_{\mathrm{dep}}\mathbb{I}_{d^5}/d^3$ (normalized state $J(w_{\mathrm{dep}}) = d^{-2}\Omega_{w_{\mathrm{dep}}}$; under $U_2^{\mathrm{BF}}$ with $I_2 = \lvert +\rangle$, $O_{2A}=0$ passes with probability $1$ on pure slots and false-positive rate $1/d$ on white noise). Model~(b) captures unflagged (unheralded) internal quantum-memory depolarization between steps where the auxiliary syndrome port is completely blind, $\mathcal{D}_w(X) = (1-w)X + w\Tr(X)\mathbb{I}_d/d$ inserted strictly on $M$ between $V_1^{(\tau)}$ and $U_2^{\mathrm{BF}}$ or any two-unitary $U_2^{(2\mathrm{u})}$ (giving $\Pr[O_{2A}=0] \equiv 1$ under $U_2^{\mathrm{BF}}$ with $I_2 = \lvert +\rangle$ and zero error flag).

\begin{theorem}[Noisy collapse, PPT threshold, grouped DW, CSS, and unflagged memory noise]
\label{thm:noise}
\leavevmode
\begin{enumerate}
  \item \emph{Whole-comb SLOCC collapse and fixed-$d$ PPT threshold.} Under $\Omega_{w_{\mathrm{dep}}}$, $R_{\mathrm{SLOCC}} = 0$ for every $w_{\mathrm{dep}} > 0$. At fixed $d$, $\lambda_{\min}(J(w_{\mathrm{dep}})^{T_A}) = w_{\mathrm{dep}}/d^5 - (1-w_{\mathrm{dep}})/d \ge 0$ for $w_{\mathrm{dep}} \ge d^4/(1+d^4)$ ($0.9999999404$ at $d = 64$), forcing $R_{\mathrm{use}}(d, w_{\mathrm{dep}}) = R_{\mathrm{Choi}}(d, w_{\mathrm{dep}}) = 0$.
  \item \emph{Same-comb ungrouped and $BC$-grouped DW (all $d \ge 3$).} On $\Omega^{(5)}_{\mathrm{bal}}(w_{\mathrm{dep}})$, $R_{\mathrm{Choi}}^{\mathrm{bal}} \le (1-w_{\mathrm{dep}})s/L$ and $R_{\mathrm{use}}^{\mathrm{bal}} \le (1-w_{\mathrm{dep}})g(p)/L$. Filtering $O_{2A} = 0$ gives $r_1 = \mathcal{R}_{\mathrm{DW},q}((1-w_{\mathrm{dep}})(q-1)/q,\, w_{\mathrm{dep}}q/d^3)$ on $AB$, and partitioning $BO_{2B}$ into $K = \lfloor q/k\rfloor$ equal blocks of size $k$ ($2 \le k \le q$) gives $r_{2,k} = \mathcal{R}_{\mathrm{DW},k}((1-w_{\mathrm{dep}})Kk/q,\, w_{\mathrm{dep}}Kk^2/d^3)$ ($k=q$ ungrouped), achieving $R_{\mathrm{use}}^{\mathrm{bal}} \ge \mathcal{H}_{\mathrm{fuse}}(r_1, r_{2,k})$. For every fixed $w_{\mathrm{dep}} \in [0, 1)$, $\lim_{d\to\infty} R_{\mathrm{Choi}}^{\mathrm{bal}} = 0$ and $\lim_{d\to\infty} R_{\mathrm{use}}^{\mathrm{bal}} = (1-w_{\mathrm{dep}})/2$. At $d = 64$, the ungrouped lower bound crosses $(1-w_{\mathrm{dep}})s/L$ at $w_{\mathrm{DW}}^\star \simeq 97.7618\%$, while equal-size grouping extends the positive gap to $w_{\mathrm{grp}}^\star \simeq 99.7288\%$ at $k = 3$ (Table~\ref{tab:noise_grp}; CSS crossings in Table~\ref{tab:noise}).
  \item \emph{Copying-comb $O_{2A}$-filtered CSS crossings.} For prime-power $k = q_{\mathrm{pr}}^\kappa \le d$, filtering $O_{2A}=0$ and a $k$-subspace gives $R_{\mathrm{use}}^{\mathrm{copy}} \ge a_k(\log_2 k/L)R_{\mathrm{CSS}}(k, z_k)$ ($a_k = 1-w_{\mathrm{dep}}+w_{\mathrm{dep}} k^2/d^3$, $z_k = w_{\mathrm{dep}} k^2/(d^3 a_k)$, with $R_{\mathrm{CSS}}$ defined in Appendix~\ref{app:noise_proofs}) via random $\mathrm{GL}_{n\kappa}(\mathbb{F}_{q_{\mathrm{pr}}})$ hashing~\cite{ManevaSmolin2002,ChenLo2007QIC}, yielding a positive crossing against $(1-w_{\mathrm{dep}})g(p)/L$ whenever $\log_2 k > g(p)$. At $k = d$, unfiltered $w_0$ maps to $w_1^\star = d w_0/[1+(d-1)w_0]$ (five labs) and $w_2^\star = d^2 w_0/[1+(d^2-1)w_0]$ (relaxed joint-$C$ Bell check; Table~\ref{tab:noise}).
  \item \emph{Unflagged memory-only depolarizing noise.} Applying $\mathcal{D}_w$ independently on $M$ between $V_1^{(\tau)}$ and $U_2^{\mathrm{BF}}$ or any two-unitary $U_2^{(2\mathrm{u})}$ yields (with $\Pr[O_{2A}=0] \equiv 1$ under $U_2^{\mathrm{BF}}$ at $I_2 = \lvert +\rangle$) at fixed $d$ that $R_{\mathrm{use}} = R_{\mathrm{Choi}} = 0$ for $w \ge d/(d+1)$ (and $R_{\mathrm{use}} \ge R_{\mathrm{Choi}} > 0$ for $w < d/(d+1)$ under $U_2^{\mathrm{BF}}$~\cite{Horodecki1997PRL}), $R_{\mathrm{Choi}}(d, w) \le (1-w)s_\tau/L \to 0$, and
  \begin{equation}
    \lim_{d\to\infty} R_{\mathrm{use}}(d, w) = \frac{\tau(1-w)}{1 + \tau(1-w)}
    \label{eq:mem_lim}
  \end{equation}
  for every fixed $\tau \in (0, 1]$ and $w \in [0, 1]$. Short pulses ($\tau = 0.15, U_2^{\mathrm{BF}}$) survive at $d = 3, w \le 0.02$ ($\ge 0.365942 > 0.358997$) and $d = 4$ ($[0,0.06]$: $\ge 0.256319 > 0.251592$; $[0.06,0.07]$: $\ge 0.242220 > 0.236497$), while at $d = 64, \tau = 1, w = 0.5$ ($K = 7, k = 9$), block-grouped DW yields $R_{\mathrm{use}} \ge 0.150175$ vs.\ $R_{\mathrm{Choi}} \le 0.032285$ [Fig.~\ref{fig:three_rates}(c)].
\end{enumerate}
\end{theorem}

\begingroup
\squeezetable
\begin{table*}[t]
\begin{minipage}[t]{0.485\textwidth}
\centering
\caption{Conservative six-decimal ungrouped versus $BC$-grouped Devetak--Winter (DW) lower bounds (LB, rounded down) on $\Omega^{(5)}_{\mathrm{bal}}(w_{\mathrm{dep}})$ at $d = 64$, compared against the same-comb static Choi upper bound (UB, rounded up, $(1-w_{\mathrm{dep}})s/L$).}
\label{tab:noise_grp}
\begin{ruledtabular}
{\scriptsize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{0.68}
\begin{tabular}{rcccc}
$w_{\mathrm{dep}}$ & Ungrouped LB & Block $k$ & Grouped LB & Static Choi UB \\
\hline
$0.980$ & $0$ & $21$ & $0.005663$ & $0.001292$ \\
$0.990$ & $0$ & $9$ & $0.002173$ & $0.000646$ \\
$0.995$ & $0$ & $5$ & $0.000654$ & $0.000323$ \\
\end{tabular}}
\end{ruledtabular}
\end{minipage}\hfill
\begin{minipage}[t]{0.485\textwidth}
\centering
\caption{Approximate whole-comb white-noise Calderbank--Shor--Steane (CSS) crossings against $(1-w_{\mathrm{dep}})g(p)/L$ ($w_0$: unfiltered; $w_1^\star$: five-lab $O_{2A}=0$ filter; $w_2^\star$: relaxed $A:B:C$ joint-$C$ check). Prime powers only ($d=6$ omitted).}
\label{tab:noise}
\begin{ruledtabular}
{\scriptsize
\setlength{\tabcolsep}{4.0pt}
\renewcommand{\arraystretch}{0.68}
\begin{tabular}{rccc}
$d$ & $w_0$ (unfilt.) & $w_1^\star$ ($O_{2A}=0$) & $w_2^\star$ (joint $C$) \\
\hline
$3$ & $0.0000\%$ & $0.0000\%$ & $0.0000\%$ \\
$4$ & $0.9480\%$ & $3.6873\%$ & $13.2800\%$ \\
$5$ & $2.4836\%$ & $11.2960\%$ & $38.9023\%$ \\
$7$ & $5.1161\%$ & $27.4014\%$ & $72.5430\%$ \\
$8$ & $6.1451\%$ & $34.3744\%$ & $80.7336\%$ \\
$16$ & $10.8112\%$ & $65.9803\%$ & $96.8781\%$ \\
$25$ & $13.1866\%$ & $79.1553\%$ & $98.9576\%$ \\
$32$ & $14.3218\%$ & $84.2496\%$ & $99.4192\%$ \\
$64$ & $16.9717\%$ & $92.8988\%$ & $99.8807\%$ \\
\end{tabular}}
\end{ruledtabular}
\end{minipage}
\end{table*}
\endgroup

For comparison across devices at $d = 64$: at $w_{\mathrm{dep}} = 90\%$ ($k = 64$), the balanced comb obeys $R_{\mathrm{use}}^{\mathrm{bal}} \ge 0.042711$ (upper bound $\le 0.066876$) vs.\ $R_{\mathrm{Choi}}^{\mathrm{bal}} \le 0.006457$, while copying CSS achieves $R_{\mathrm{use}}^{\mathrm{copy}} \ge 0.076063$; at $w_{\mathrm{dep}} = 96\%$ ($k = 27$), $R_{\mathrm{use}}^{\mathrm{bal}} \ge 0.012175$ (upper bound $\le 0.026751$) vs.\ $R_{\mathrm{Choi}}^{\mathrm{bal}} \le 0.002583$, while copying CSS achieves $R_{\mathrm{use}}^{\mathrm{copy}} \ge 0.027340$ (crossing at $96.5298\%$). Notice that $w_{\mathrm{dep}}$ replaces an entire call, so these high percentages reflect the built-in $O_{2A}=0$ flag and $O(1/d^3)$ isotropic dilution across $d^5$-dimensional five-port space rather than single-gate fault-tolerance thresholds; by contrast, Theorem~\ref{thm:noise}(4) removes the error flag entirely for memory-only depolarization.

Finally, comparing all fifteen nontrivial bipartitions of $\Omega^{(5)}_{\mathrm{bal}}$ separates three distinct metrics. Equality with $\Omega^{(5)}_{\mathrm{GHZ}}$ holds on $13/15$ cuts at $d = 3$ (failing $(0,4)$ and $(0,2,3)$) and on $10/15$ cuts for $d \ge 4$ (failing $(0,1)$, $(0,4)$, $(0,1,2)$, $(0,1,3)$, and $(0,2,3)$). Saturation of the cut-rank logarithm $\log_2\rank_Q$ matches those same counts. By contrast, saturation of the absolutely maximally entangled $\mathrm{AME}(5, d)$ dimension cap $S_{\max}(Q) = \min(\lvert Q\rvert, 5 - \lvert Q\rvert)\log_2 d$ holds on $11/15$ cuts at $d = 3$ and $9/15$ cuts for $d \ge 4$, compared with $13/15$ for $\Omega^{(5)}_{\mathrm{GHZ}}$.

\section{Discussion and Open Directions}
\label{sec:discussion}

Choi--Jamio\l{}kowski duality represents a sequential quantum process faithfully as a static operator, yet matching all ten two-port density matrices entrywise and all fifteen bipartite Schmidt spectra still fails to determine active multipartite capacity, while two-unitary step-two couplings invert exact stochastic order across every dimension from four onward. Together, these results furnish a reusable diagnostic framework for non-Markovian quantum memories and repeater nodes beyond static Choi-state benchmarks, combining the five-port causal-PPT dichotomy, collective two-body Dicke Hamiltonian, short-pulse single-qutrit and two-qubit separations, sharp inverse-dimension and polynomial-decay frontiers, ten-marginal and two-unitary testbeds, multicall exponential strong converses, block-grouped Devetak--Winter bounds, and unflagged memory-noise rescaling law. Experimentally, short Dicke pulses and two unit-conversion pulses test active-over-static separation on qutrit and multiqubit ports, four-controlled-NOT and binary-phase circuits test single-call ten-marginal and fifteen-cut blindness on two qubits per port, and three-qubit-per-port circuits test unit-conversion active gain at dimension eight across multilevel or multimode trapped-ion, superconducting, cavity-QED, and photonic processors.

Several concrete directions remain open. Because independent and identically distributed probes already reach the asymptotic active ceiling of one half, it remains to establish whether cross-round adaptivity yields any gain at finite dimension, to determine exact static rates at unit conversion for dimensions three through six, and to close the finite-dimension gap on the active capacity. Extending the causal-PPT dichotomy and broadcast Pareto frontiers to multistep combs with three or more sequential memories would capture deeper non-Markovian causal constraints. Under noise, extending active-over-static advantage to general gate noise, correlated noise, or accessible noise environments, and constructing Calderbank--Shor--Steane distillation protocols for composite dimensions such as six, remain open. Whether the exponential strong converse holds tightly down to the true active capacity rather than only above the single-copy entropy upper bound likewise remains unsettled.

\section*{DATA AVAILABILITY}

The analytical evaluation scripts, figure-generation code, and numerical data archive reproducing Tables~\ref{tab:rates}--\ref{tab:noise}, \ref{tab:ledger}, and~\ref{tab:provenance} and Figs.~\ref{fig:access_models}--\ref{fig:three_rates} are provided in \texttt{anc/} (indexed in \texttt{anc/anc\_manifest.json}).

\section*{CONFLICTS OF INTEREST}

The authors declare no competing interests.

\section*{AI USE DISCLOSURE}

The authors formulated the research questions, physical models, and theoretical framework, and take full responsibility for the manuscript. Gemini Carbon, Gemini Helium, Gemini Neon, GPT-6.3 Astra, and Claude Fable~5.2 were used across stages to explore candidate constructions and proof arguments, check derivations, search for counterexamples, verify references, edit \LaTeX{} prose, and draft analytical verification and Matplotlib plotting scripts. The authors specified the assumptions and tests, verified all retained proofs analytically, consulted the cited sources, and checked numerical and plotted outputs against closed-form expressions and state-vector calculations.

\appendix

\section{Baselines, local-branch contraction, and cut-rank parity}
\label{app:comb_basics}

\begin{proof}[Proof of Lemma~\ref{lem:branch}]
Index the $n$ calls causally as $t_{\mathrm{c}} = 1, \dots, n$. Fixing every classical measurement outcome and every final product-basis readout on discarded ancillas replaces each local instrument by Kraus operators acting solely on that laboratory's registers and persistent local memory. Grouping $(I_2, O_{2A}, O_{2B})$ into $C$ and absorbing $U_2$ into $M_C$ leaves $(M_A\otimes M_B\otimes M_C)(\lvert J_{V_1}\rangle^{\otimes n})$. A pure five-port comb is \emph{step-two-decodable} if: (a)~five-lab TP-LOCC decodes $n + o(n)$ static copies of $J$ to $n$ copies of $\lvert J_{V_1}\rangle$ within vanishing trace distance; and (b)~five-lab TP-LOCC simulates $n$ active calls to $V_1$ from $n + o(n)$ active calls to the comb within vanishing trace distance uniformly over arbitrary reference systems and valid adaptive histories (exact for $U_2^{\mathrm{BF}}$; alternating Bell-seed teleportation for $U_2^{(2\mathrm{u})}$). Independently, for \emph{every} pure five-port comb under exact SLOCC, local standard-Bell postselection across each input port of $J^{\otimes n}$ simulates any $n$-call protocol with history-independent probability $d^{-4n}$ ($d^{-2}$ per input port), so $R_{\mathrm{SLOCC}}$ coincides across both input models even noiselessly.
\end{proof}

\begin{proposition}[Excluded minimal embeddings and four-port/mixed baselines]
\label{prop:barriers}
Let $d \ge 3$ and $d_{I_2} \ge 2$.
\begin{enumerate}
  \item Pure two-step combs obeying Eq.~\eqref{eq:comb_axioms} with dimensions $(1, d, d, d)$ or $(d, d, d, d)$ have $\rank(\Omega^{(1)}) = 1$ ($d_M = 1$); dimensions $(d, d, 1, d)$ satisfy Eq.~\eqref{eq:comb_nosig} vacuously.
  \item Any pure four-port comb with step-two isometry $V_2 : \mathcal{H}_M\otimes\mathcal{H}_{I_2'} \to \mathcal{H}_{O_2}$ reduces locally via $V_2^\dagger$ at $O_2$ to $V_1(I_1, O_1, M)\otimes\lvert\Phi^+_{d_{I_2}}\rangle_{I_2 I_2'}$ ($\lvert\Phi^+_D\rangle = D^{-1/2}\sum_{y=0}^{D-1}\lvert y,y\rangle$).
  \item Coupling $V_1^{\mathrm{GHZ}}$ or $\widetilde{V}_1^{\mathrm{CW}}$ to $U_2\lvert m, y\rangle = \lvert (m+y)\bmod d, y\rangle_{O_2}$ gives valid pure four-port combs matching all seven cut ranks $(d, d, d d_{I_2}, d d_{I_2}, d d_{I_2}, d_{I_2}, d)$; setting $d_{I_2} = d$ and tracing out the $y$-record subregister of $O_2$ (keeping the $I_2$ reference) produces a rank-$d$ mixed causal comb on $(d, d, d, d)$ with memory $d_M = d$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (1), $\rank(\Tr_{O_2}(\Omega)) \le d_{O_2}$ forces $\rank(\Omega^{(1)}) = 1$. For (2), $V_2^\dagger V_2 = \mathbb{I}_{M I_2'}$. For (3), $\Omega_{\mathrm{mix}} = \sum_{y_0=0}^{d-1}\lvert\psi_{y_0}\rangle\langle\psi_{y_0}\rvert$ with $\lvert V_1\rangle = \sqrt{d}\lvert J_{V_1}\rangle$ and $\langle i_1,o_1,i_2,o_2\vert\psi_{y_0}\rangle = \delta_{i_2,y_0}\langle i_1,o_1,(o_2-y_0)\bmod d\vert V_1\rangle$ gives $\Omega_{\mathrm{mix}} \succeq 0$, $\Tr_{O_2}(\Omega_{\mathrm{mix}}) = (\Tr_M\lvert V_1\rangle\langle V_1\rvert)\otimes\mathbb{I}_d$, and Choi rank $d$.

For $\Omega^{(5)}_\tau$ ($\tau \in (0, 1]$), $U_2^{\mathrm{BF}\dagger}U_2^{\mathrm{BF}} = \mathbb{I}_{d^2}$ proves causality and $\Tr\Omega^{(5)}_\tau = d^2$. The seven cuts keeping $(3,4)$ together inherit rank $d$ on $(0),(0,1),(0,1,3,4),(0,2,3,4)$ and $d^2$ on $(0,2),(0,1,2),(0,3,4)$. For the eight cuts separating $3$ from $4$, applying $\mathcal{F}_d^\dagger$ on $I_2$ (index $\tilde{y}$) and $\mathcal{F}_d$ on $O_{2B}$ (index $\tilde{m}$) yields
\begin{equation}
  \widetilde{\Psi}_{i_1, o_1, \tilde{y}, \alpha, \tilde{m}} = d^{-1/2}\delta_{\tilde{y},\alpha}\, e^{2\pi i \tilde{m}\alpha/d}\,\widehat{V}_{i_1, o_1, \tilde{m}},
  \label{eq:a_slices}
\end{equation}
with $\widehat{V}_{i_1,o_1,\tilde{m}} = \sum_{m=0}^q e^{2\pi i\tilde{m}m/d}V_{i_1,o_1,m}$. For $V_1^{(\tau)}$, the lower-right $q\times q$ block of $\widehat{V}_{:,:,\tilde{m}}$ is $\sqrt{1-\tau/q}\,\mathbb{I}_q$, with $(0,0)$ Schur complement
\begin{equation}
  \Sigma_{\tilde{m}}(\tau) = i\sqrt{1-\tau} - \frac{\tau}{q\sqrt{1-\tau/q}}\sum_{j=1}^{q} e^{4\pi i \tilde{m} j/d}.
  \label{eq:a_schur}
\end{equation}
This is strictly nonzero for every $\tau \in (0,1]$ and $d \ge 3$ ($\operatorname{Im}\Sigma_{\tilde{m}} > 0$ for $\tau < 1$; proportional to $-(d-1)$ or $+1$ at $\tau = 1$), proving $15/15$ cut-rank match and irreducibility ranks $(d, d^2)$ on $\{I_2, O_{2A}\}$ and $\{I_2, O_{2B}\}$.

For Eq.~\eqref{eq:dicke_ham}, $H_{\mathrm{int}}$ annihilates cross terms between $\mathcal{S}_0 = \operatorname{span}\{\lvert 0,0\rangle, \lvert\Phi_q\rangle\}$ (collective Rabi frequency $\sqrt{q}\,g_{\mathrm{pair}}$) and each $\mathcal{S}_j = \operatorname{span}\{\lvert j,0\rangle, \lvert 0,j\rangle\}$ ($1 \le j \le q$, hopping frequency $g_{\mathrm{hop}}$), so $e^{-i H_{\mathrm{int}} t_{\mathrm{int}}}(D_{\mathrm{in}}\otimes\lvert 0\rangle_M) = V_1^{(\tau)}$ identically at $\sqrt{q}\,g_{\mathrm{pair}} t_{\mathrm{int}} = \arcsin\sqrt{\tau}$ and $g_{\mathrm{hop}} t_{\mathrm{int}} = \arcsin\sqrt{\tau/q}$. Even untuned $g_{\mathrm{hop}} = g_{\mathrm{pair}} = g_0$ at $g_0 t_{\mathrm{int}} = \pi/(2\sqrt{q})$ converts vacuum with unit probability while leaking $\sin^2(g_0 t_{\mathrm{int}}) = \pi^2/(4q) + O(q^{-2})$ per nonzero mode, yielding $d R_{\mathrm{Choi}} \to 2(1+\pi^2/4)$ versus $R_{\mathrm{use}} \to 1/2$ ($R_{\mathrm{use}} \ge 0.499950$ vs.\ $R_{\mathrm{Choi}} \le 0.103778$ at $d = 64$). Furthermore, $V_1^{(\tau)}$ commutes with $U_{\mathbf{s},\pi_{\mathrm{p}}} = \lvert 0\rangle\langle 0\rvert + \sum_{j=1}^q s_j\lvert\pi_{\mathrm{p}}(j)\rangle\langle j\rvert$ ($\mathbf{s} \in \{\pm 1\}^q, \pi_{\mathrm{p}} \in S_q$); twirling any $\sigma \succeq 0$ by concavity reduces $E^\star(V_1^{(\tau)})$ to $\sigma_x = \diag(x, (1-x)/q, \dots, (1-x)/q)$, where equating $1 - x = \tau x + (\tau/q)(1-x)$ yields Eq.~\eqref{eq:xtau_star} and combing $\sigma_x$ at $B$~\cite{SalekWinter2022TIT} certifies the $\tau = 0.15$ separations at $d = 3, 4$.
\end{proof}

\section{Proofs of Theorem~\ref{thm:pareto} and Propositions~\ref{prop:poly_partial}--\ref{prop:ols_full}}
\label{app:pareto_proofs}

\begin{proof}[Proof of Theorem~\ref{thm:pareto}]
For Part~(1), let $P\mid Q$ ($p_0 = \lvert P\rvert$, $q_0 = \lvert Q\rvert$, $p_0 + q_0 = 5$) minimize $e_0 = S(J_P)$ among all twelve target-separating cuts of $J = \lvert J\rangle\langle J\rvert$. By multihelper entanglement of assistance~\cite{SmolinVerstraeteWinter2005PRA} proved for arbitrary party number in Section~7 (Section~VII of arXiv:quant-ph/0512247) of Ref.~\cite{HorodeckiOppenheimWinter2007CMP}, helpers extract $AB$ and $AO_{2B}$ Bell pairs at bit rates at least $e_0$, giving $e_0/(2L) \le R_{\mathrm{Choi}} \le e_0/L$; with top eigenvalue $1 - \delta_{\mathrm{cut}}$ of $J_P$, $-\log_2(1-\delta_{\mathrm{cut}}) \le e_0$ and $H_2(\delta_{\mathrm{cut}}) \le e_0 \le 2L R_{\mathrm{Choi}}$ force $\delta_{\mathrm{cut}} = O_d(R_{\mathrm{Choi}}/\log_2(1/R_{\mathrm{Choi}}))$ as $R_{\mathrm{Choi}} \to 0$. In the Schmidt basis $\lvert J\rangle = \sum_r \sqrt{\lambda_r}\lvert u_r\rangle_P\lvert v_r\rangle_Q$ ($\lambda_1 = 1-\delta_{\mathrm{cut}}$), $B_{\mathrm{PPT}} = (J_P + a_{\mathrm{cut}}\mathbb{I}_P)\otimes(J_Q^\top + b_{\mathrm{cut}}\mathbb{I}_Q)$ is diagonal on $\{\lvert u_r, \overline{v}_{r'}\rangle\}$ ($J_Q^\top = \sum_r\lambda_r\lvert\overline{v}_r\rangle\langle\overline{v}_r\rvert$) with entries $(\lambda_r+a_{\mathrm{cut}})(\lambda_{r'}+b_{\mathrm{cut}})$, and $\lambda_r(1-\lambda_r) \le \delta_{\mathrm{cut}} = a_{\mathrm{cut}} b_{\mathrm{cut}}$ implies that $(\lambda_r+a_{\mathrm{cut}})(\lambda_r+b_{\mathrm{cut}}) \ge \lambda_r$ and $-B_{\mathrm{PPT}} \preceq J^{T_Q} \preceq B_{\mathrm{PPT}}$ (cf.\ Ref.~\cite{GourScandolo2021PRA}). Because $\Tr_{O_{2A}O_{2B}} J = J_{I_1 O_1}\otimes(\mathbb{I}_{I_2}/d)$ already factors off $\mathbb{I}_{I_2}/d$ and $\Tr_{O_1} J_{I_1 O_1} = \mathbb{I}_{I_1}/d$, every product term in $d^2 B_{\mathrm{PPT}}/\Tr B_{\mathrm{PPT}}$ (with $\Tr B_{\mathrm{PPT}} = (1 + d^{5/2}\sqrt{\delta_{\mathrm{cut}}})^2$) satisfies Eq.~\eqref{eq:comb_axioms}. Conjugating $Q$-side Kraus operators of any $n$-call five-lab TP-LOCC protocol gives $\sigma_n^{T_Q} = \widetilde{\mathcal{T}}((J^{T_Q})^{\otimes n})$ and $\lVert\sigma_n^{T_Q}\rVert_1 \le (\Tr B_{\mathrm{PPT}})^n$. Across every 1-vs-2 split of $\lvert\mathrm{GHZ}_{D_{\mathrm{t}}}\rangle\langle\mathrm{GHZ}_{D_{\mathrm{t}}}\rvert$ ($D_{\mathrm{t}} \ge 2$), the partial transpose has nonzero eigenvalues $D_{\mathrm{t}}^{-1}$ (multiplicity $D_{\mathrm{t}}$) and $\pm D_{\mathrm{t}}^{-1}$ (pairs for $j < j'$, plus $D_{\mathrm{t}}^3 - D_{\mathrm{t}}^2$ zeros), giving spectral norm $D_{\mathrm{t}}^{-1}$ and $F_{\mathrm{GHZ}}(\sigma_n, \lvert\mathrm{GHZ}_{D_{\mathrm{t}}}\rangle) \le D_{\mathrm{t}}^{-1}(1 + d^{5/2}\sqrt{\delta_{\mathrm{cut}}})^{2n}$ for all $n \ge 1$; setting $D_{\mathrm{t}} = d^{m_n}$ proves Eq.~\eqref{eq:ppt_dichotomy}. Coupling $V_1^{\mathrm{GHZ}}$ to $U_2\lvert m,y\rangle = e^{i(\pi/m_{\mathrm{ph}})\delta_{m,0}\delta_{y,0}}\lvert m,y\rangle$ ($m_{\mathrm{ph}} \ge 2$) gives $R_{\mathrm{Choi}} = \Theta_d(m_{\mathrm{ph}}^{-2}\log m_{\mathrm{ph}})$ and ($m_{\mathrm{ph}}$-call coherent phase accumulation) $R_{\mathrm{use}} \ge 1/(m_{\mathrm{ph}}L) = \Omega_d(\sqrt{R_{\mathrm{Choi}}/\log_2(1/R_{\mathrm{Choi}})})$.

For Parts~(2) and~(3), write $\beta = S(\mathcal{N}_B(\mathbb{I}_d/d))$ and $\gamma = S(\mathcal{N}_M(\mathbb{I}_d/d))$. Centering tripartite combing at $A$~\cite{YangEisert2009PRL,StreltsovMeignantEisert2020PRL,SalekWinter2022TIT} (Lemma~8 of Ref.~\cite{SalekWinter2022TIT}) gives $\min\{\beta,\gamma,L/2\} \le L R_{\mathrm{Choi}} \le \min\{L,\beta,\gamma\}$. For adaptive calls producing $\sigma_n$ with $\frac{1}{2}\lVert\sigma_n - G\rVert_1 \le \epsilon_n \le 1/4$ ($G = \lvert\mathrm{GHZ}_d\rangle\langle\mathrm{GHZ}_d\rvert^{\otimes m_n}$), set $\bar{\sigma} = n^{-1}\sum_{t_{\mathrm{c}},\mathbf{c}} p_{t_{\mathrm{c}},\mathbf{c}}\sigma_{t_{\mathrm{c}},\mathbf{c}}$ (where $\sigma_{t_{\mathrm{c}},\mathbf{c}}$ is the conditional input given in-protocol outcome transcript $\mathbf{c}$, with probability $p_{t_{\mathrm{c}},\mathbf{c}}$), defer discarded-ancilla measurements until after call $n$, and let $E_{s_{\mathrm{pt}}}$ ($s_{\mathrm{pt}} \in \{A,B,C\}$) be the final pure-branch average entropy across $s_{\mathrm{pt}}:s_{\mathrm{pt}}^c$ (readout on discarded ancillas after call $n$ cannot raise this by concavity). Applying Fuchs--van de Graaf, Jensen, Araki--Lieb~\cite{ArakiLieb1970}, subadditivity, concavity, and Audenaert continuity~\cite{Audenaert2007} gives
\begin{equation}
  \begin{aligned}
    &(1 - \sqrt{\epsilon_n}) m_n L - H_2(\sqrt{\epsilon_n}) \\
    &\quad \le \min\{E_A, E_B, E_C\} \\
    &\quad \le n\min\{S(\bar{\sigma}), S(\mathcal{N}_B\bar{\sigma}), S(\mathcal{N}_M\bar{\sigma})\} \le n\,E^\star(V),
  \end{aligned}
  \label{eq:b_var}
\end{equation}
yielding $E^\star/(2L) \le R_{\mathrm{use}} \le E^\star/L$. From $\mathbb{I}_d/d = \sigma/d + (1-1/d)\tau_{\mathrm{rem}}$ ($\tau_{\mathrm{rem}} \succeq 0$), concavity yields Eq.~\eqref{eq:univ_d}. For the fixed-$d$ supremum, $V_\epsilon\lvert 0\rangle = \sqrt{1-\epsilon}\lvert 0,0\rangle + \sqrt{\epsilon}\lvert 1,1\rangle$, $V_\epsilon\lvert j\rangle = \lvert j,0\rangle$ ($j > 0$) has $R_{\mathrm{Choi}} = H_2(\epsilon/d)/L$ and (with diagonal probe $\diag(1-\sqrt{\epsilon}, \sqrt{\epsilon}, 0, \dots, 0)$) $R_{\mathrm{use}} \ge H_2((1-\sqrt{\epsilon})\epsilon)/L$, whose ratio tends to $d$ as $\epsilon \downarrow 0$.

Assume $R_{\mathrm{Choi}} = O(1/d)$ and $R_{\mathrm{use}} \to u > 0$, relabeling the smaller-entropy output $M$ so that $\gamma = L R_{\mathrm{Choi}} = O(L/d)$. Let $\rho_M$ have top eigenvalue $1 - T/d$ ($0 < T = O(1)$) and eigenvector $\lvert m_0\rangle$. Define $\Pi_\perp = \mathbb{I}_d - \lvert m_0\rangle\langle m_0\rvert$, $\mathcal{N}_\perp(Y) = \Pi_\perp\mathcal{N}_M(Y)\Pi_\perp$, $\Gamma = \mathcal{N}_\perp^\ast(\mathbb{I}_d)$ ($0 \preceq \Gamma \preceq \mathbb{I}_d$, $\Tr\Gamma = T$), $P_\Gamma = \mathbf{1}_{[L^{-2},1]}(\Gamma)$ ($r_\Gamma = \rank P_\Gamma \le T L^2$), $\bar{P}_\Gamma = \mathbb{I}_d - P_\Gamma$, and $F(Y) = (\Tr Y)S(Y/\Tr Y)$. For maximizer $\sigma^\star$ with $\mu = \Tr P_\Gamma\sigma^\star$, pinching gives $\mu \le 1 - u + o(1)$, while $\sigma^\star \preceq (1+L^{-1})P_\Gamma\sigma^\star P_\Gamma + (1+L)\bar{P}_\Gamma\sigma^\star\bar{P}_\Gamma$ gives $(u-o(1))L \le (1+L^{-1})F(\mathcal{N}_\perp(P_\Gamma\sigma^\star P_\Gamma)) + O(1) \le \mu L + O(1)$, forcing $u \le 1/2$ and $F(\mathcal{N}_\perp(P_\Gamma)) \ge [u/(1-u)-o(1)]L$. Letting $\lvert J_V\rangle = d^{-1/2}\sum_{j=0}^{d-1}\lvert j\rangle_A V\lvert j\rangle_{BM}$ and $\lvert\chi\rangle = (\mathbb{I}_{AB}\otimes\Pi_\perp)\lvert J_V\rangle/\sqrt{T/d}$ (with subsystem entropies $S_\chi$):
\begin{itemize}
  \item In general ($\kappa_B = 2$): $\mathbb{I}_d \succeq P_\Gamma$ implies that $T S_\chi(M) = F(\mathcal{N}_\perp(\mathbb{I}_d)) \ge F(\mathcal{N}_\perp(P_\Gamma)) \ge [u/(1-u)-o(1)]L$, giving $T \ge u/(1-u)-o(1)$ and $d R_{\mathrm{Choi}} = (d/L)H_2(T/d) + (T/L)S_\chi(M) \ge 2u/(1-u)-o(1)$.
  \item Under $\rho_B = \mathbb{I}_d/d$ ($\kappa_B = 4$): subtracting the isospectral reduced states of $\lvert\psi_0\rangle\langle\psi_0\rvert$ ($\lvert\psi_0\rangle = (\mathbb{I}_{AB}\otimes\langle m_0\rvert)\lvert J_V\rangle$) preserves $S_\chi(A) = S_\chi(B)$. Projecting $A$ onto $\{P_\Gamma^\top, \bar{P}_\Gamma^\top\}$ gives $T S_\chi(M) \ge 2 F(\mathcal{N}_\perp(P_\Gamma)) - 2 T\log_2 r_\Gamma - T \ge [2u/(1-u)-o(1)]L$, doubling the coefficient to $4u/(1-u)$.
\end{itemize}
Attainability for $\kappa_B = 2$ follows from $V\lvert 0\rangle = i\sqrt{1-\tau}\lvert 0,0\rangle + \sqrt{\tau/q}\sum_{j=1}^q\lvert j,j\rangle$, $V\lvert j\rangle = \lvert j,0\rangle$ ($j \ge 1$, $\tau = u/(1-u)$), giving $d R_{\mathrm{Choi}} \to 2\tau$ and $R_{\mathrm{use}} \to \tau/(1+\tau)$ with unit $AB$ pass probability. For $\kappa_B = 4$, $\Omega^{(5)}_\tau$ has $d R_{\mathrm{Choi}} \to 4\tau$, and Eq.~\eqref{eq:b_var} gives $\limsup R_{\mathrm{use}} \le \tau/(1+\tau)$, attained by feeding $\lvert 0\rangle$ on a fraction $1/(1+\tau)$ of calls and projecting $\{0\}$ vs.\ $\{1,\dots,q\}$ (keeping nonzero outcomes, pass probability $\tau$, giving $\lvert\Phi_q\rangle_{BM}$) while feeding nonzero half-Bell states on a fraction $\tau/(1+\tau)$ of calls keeping $M = 0$ (pass probability $1-\tau/q$, giving $\lvert\Phi_q\rangle_{AB}$), or by an i.i.d.\ probe with zero weight $x = 1/(1+\tau)$ combed at $B$ ($(S(A),S(B),S(M))/L \to (u, 2u, u)$). For $n = 2$ ($\tau \ge 1 - 1/q$, hopping probability $r_{\mathrm{hop}}$, $I_2 = \lvert +\rangle, O_{2A} = \lvert 0\rangle$), call~1 ($I_1 = \lvert 0\rangle$, phase $-i$ on $\lvert 0\rangle_{B_1}$) has Schmidt probabilities $(1-\tau, \tau/q, \dots, \tau/q)$ (components $p_i \le 1/q$); diagonal Kraus operators $K_i$ with weight $w_i = 1 - q p_i \ge 0$ (entries $\sqrt{w_i/(q p_j)}$ for $j \neq i, p_j > 0$ and $0$ otherwise, plus zero-support completion) and synchronized relabeling prepare exact $\lvert\Phi_q\rangle_{B_1 O_{2B,1}}$. Call~2 (half of $\lvert\Phi_q\rangle_{AI_1}$) gives $\sqrt{1-r_{\mathrm{hop}}}\,\lvert\Phi_q\rangle_{AB_2}\lvert 0\rangle_{O_{2B,2}} + \sqrt{r_{\mathrm{hop}}}\,\lvert 0\rangle_{B_2}\lvert\Phi_q\rangle_{AO_{2B,2}}$; a binary $\{0, \neq 0\}$ test on $O_{2B,2}$ (without reading nonzero labels) selects hub fusion at $B$ or $O_{2B}$, where the reversible modular-difference unitary $\lvert a, b\rangle \mapsto \lvert (a-b)\bmod q, b\rangle$, measurement of $s_{\mathrm{diff}} = (a-b)\bmod q$, and shifting $A$ by $-s_{\mathrm{diff}}\bmod q$ yield exact $\lvert\mathrm{GHZ}_q\rangle_{AB_1 O_{2B,1}}$ ($F_{\mathrm{use}}^{(2)} = 1$, no postselection), realizing the instrument $M_{s_{\mathrm{diff}}} = \sum_{b=0}^{q-1}\lvert b\rangle\langle(b+s_{\mathrm{diff}})\bmod q, b\rvert$ ($\sum_{s_{\mathrm{diff}}=0}^{q-1} M_{s_{\mathrm{diff}}}^\dagger M_{s_{\mathrm{diff}}} = \mathbb{I}_{q^2}$) on $\{0,\dots,q-1\}^2$ (whereas a projective difference measurement discarding the call-2 register still holding $a$ leaves fidelity $1/q$). Statically, the $M_1 = M_2 = 0$ component has weight $\lambda_0 = [1-(\tau+q r_{\mathrm{hop}})/d]^2$; if $\lambda_0 \le 1/q$ the trivial cap $1$ holds, while if $\lambda_0 > 1/q$ [equivalently $\tau + q r_{\mathrm{hop}} < d(1 - q^{-1/2})$], normalizing it to the product state $\lvert u_0\rangle$ across $AB:C$ (mapped to $J^{\otimes 2}$ via $(\mathbb{I}_{AB}\otimes W)^{\otimes 2}$ for $W\lvert m\rangle = \allowbreak d^{-1/2}\sum_y\lvert y\rangle_{I_2} U_2^{\mathrm{BF}}\lvert m,y\rangle$, or absorbing $W^{\otimes 2}$ into $\mathcal{E}$) with separable target overlap $a_0 \le 1/q$ and letting $F_2 = \Tr G_q\mathcal{E}(J^{\otimes 2})$ ($G_q = \lvert\mathrm{GHZ}_q\rangle\langle\mathrm{GHZ}_q\rvert$), Cauchy--Schwarz on binary POVM $\{\mathcal{E}^\ast(G_q), \mathbb{I}-\mathcal{E}^\ast(G_q)\}$ yields $\sqrt{\lambda_0} \le \sqrt{a_0 F_2} + \sqrt{(1-a_0)(1-F_2)}$, capping $F_{\mathrm{Choi}}^{(2)} \le [\sqrt{\lambda_0/q}+\sqrt{(1-\lambda_0)(1-1/q)}]^2 < 1$. At calibrated $\tau = 1$ ($r_{\mathrm{hop}} = 1/q$), $\lambda_0 = (1-2/d)^2 > 1/q$ separates all $d \ge 5$ ($\le 0.985693, 0.930857, 0.744650, 0.481125, 0.135508, 0.034836$ at $d = 5, 6, 9, 16, 64, 256$); at $\tau = 1 - 1/q$, both balanced ($r_{\mathrm{hop}} = \tau/q$: $\le 0.987005$ at $d = 4$) and equal couplings ($g_{\mathrm{hop}} = g_{\mathrm{pair}} = g_0, g_0 t_{\mathrm{int}} = \alpha_{\mathrm{eq}}/\sqrt{q}$ with $\alpha_{\mathrm{eq}} = \arccos(1/\sqrt{q})$: $\le 0.996072$ at $d = 4$, $\le 0.551949$ at $d = 16$) separate every $d \ge 4$ since $q r_{\mathrm{hop}} = q\sin^2(\alpha_{\mathrm{eq}}/\sqrt{q}) < \alpha_{\mathrm{eq}}^2 < q + 1/q - \sqrt{q} - 1/\sqrt{q}$ for all $q \ge 3$ (reference padded baseline gave $d \ge 9$, $7/9$ at $d = 4, \tau = 1$). At subthreshold $\tau = 1/2, d = 4$ ($q = 3$), complete diagonal Kraus operators $K_i = q^{-1/2}\lvert 0\rangle\langle 0\rvert + (q-1)^{-1/2}\sum_{1\le j\le q, j\neq i}\lvert j\rangle\langle j\rvert$ ($i = 1,\dots,q$) plus the same call-2 fusion attain unconditional $\lvert\mathrm{GHZ}_3\rangle$ fidelity $(3+2\sqrt{2})/6 \simeq 0.971405$ vs.\ caps $0.946874$ (balanced) and $0.958795$ (equal-coupling), witnessed by commuting parity projectors $P_Z = \sum_{j=0}^{q-1}\lvert j,j,j\rangle\langle j,j,j\rvert$ and $P_X = \sum_{x_1+x_2+x_3\equiv 0\pmod q}\lvert x_1,x_2,x_3\rangle_X\langle x_1,x_2,x_3\rvert_X$ ($\lvert x\rangle_X = \mathcal{F}_q\lvert x\rangle$) obeying $P_Z P_X = \lvert\mathrm{GHZ}_q\rangle\langle\mathrm{GHZ}_q\rvert$ and $F_{\mathrm{GHZ}} \ge p_Z + p_X - 1$ ($p_{Z,X} = \Tr P_{Z,X}\sigma$~\cite{LiHanZhu2020PRApplied}; Hoeffding tail $2 e^{-2 N_{\mathrm{s}}\varepsilon_{\mathrm{s}}^2}$ over $N_{\mathrm{s}}$ shots per basis, and ideal gap $> 4\epsilon_{\mathrm{m}}$ tolerates per-call comb trace-distance deviation $\le \epsilon_{\mathrm{m}}$, with readout calibration error accounted for separately). For $R_{\mathrm{SLOCC}}(\Omega^{(5)}_\tau)$, scaling nonzero indices of $G_0 + G_1$ by $\sqrt{\zeta}$ and interpolating over $n+1$ points using a Bell-fused $\lvert\mathrm{GHZ}_{n+1}\rangle$ ($2\lceil\log_2(n+1)\rceil$ extra copies) yields $R_{\mathrm{SLOCC}} = g(1/3)/L \to 2/3$~\cite{Strassen1991,CVZ2021ToC,CVZ2023}.

To confirm the controlled-transposition contrast in Part~(1), attach $U_2\lvert m, y\rangle_{MI_2} = \lvert m, \pi_m(y)\rangle_{O_{2A}O_{2B}}$ to $V_1^{\mathrm{GHZ}}$, where $\pi_m$ swaps $0 \leftrightarrow m$ for $1 \le m < k_{\mathrm{tr}}$ ($2 \le k_{\mathrm{tr}} \le d$ with $d \ge 3$) and is the identity otherwise. Actively setting $I_2 = \lvert 0\rangle$, restricting $I_1$ to $\{0,\dots,k_{\mathrm{tr}}-1\}$, and measuring $O_{2A}$ in the DFT basis (canceling the phase on $A$) produces $\lvert\mathrm{GHZ}_{k_{\mathrm{tr}}}\rangle_{ABO_{2B}}$ in one call ($R_{\mathrm{use}} \ge (\log_2 k_{\mathrm{tr}})/L$). Statically, $d^{-1}\lvert\Psi^{(5)}\rangle = d^{-1/2}\sum_{m=0}^{d-1}\lvert m,m,m\rangle_{ABO_{2A}}\lvert\eta_m\rangle_{I_2 O_{2B}}$ with $\lvert\eta_m\rangle = d^{-1/2}\sum_y\lvert y,\pi_m(y)\rangle$ obeys $R_{\mathrm{Choi}} \le S(\rho_{I_2 O_{2B}})/L$ across $\{I_2,O_{2B}\}:\{A,B,O_{2A}\}$, where $\rho_{I_2 O_{2B}} = d^{-1}\sum_{m=0}^{d-1}\lvert\eta_m\rangle\langle\eta_m\rvert$ (negative $I_2\to O_{2B}$ state-merging cost~\cite{HorodeckiOppenheimWinter2007CMP} after Fourier erasure of $O_{2A}$). At $k_{\mathrm{tr}} = 2$, $\langle\eta_0\vert\eta_1\rangle = 1 - 2/d$ gives nonzero eigenvalues $[d^2 \pm \sqrt{d^4 - 16(d-1)^2}]/(2d^2)$ and $\lVert J^{T_{I_2 O_{2B}}}\rVert_1 = 1 + 4(d-1)/d^2$ (giving one-copy static fidelity cap $\frac{1}{2} + \frac{2(d-1)}{d^2}$ vs.\ $1$ in one active call), so $64\,R_{\mathrm{Choi}} \le 0.116047 < 1/6 \le R_{\mathrm{use}}$ at $d = 64$. Along $k_{\mathrm{tr}} = \lfloor d/L\rfloor$ ($d \ge 4$), pinching onto $\{\lvert\eta_0\rangle\langle\eta_0\rvert,\Pi_{\eta_0}^\perp\}$ ($\Pi_{\eta_0}^\perp = \mathbb{I}_{d^2} - \lvert\eta_0\rangle\langle\eta_0\rvert$) gives tail weight $q_\perp = [(k_{\mathrm{tr}}-1)/d][1-(1-2/d)^2] \le 4k_{\mathrm{tr}}/d^2$ and rank at most $k_{\mathrm{tr}}-1$ on $\Pi_{\eta_0}^\perp$, while the $(k_{\mathrm{tr}}-2)$-fold zero-sum eigenvalue $3/d^2$ of $\rho_{I_2 O_{2B}}$ (all other target-separating cuts having entropy $\ge L$) gives $e_0 \ge 3(k_{\mathrm{tr}}-2)d^{-2}\log_2(d^2/3) = \Omega(1/d)$, giving $R_{\mathrm{Choi}} = \Theta(1/(dL))$ while $R_{\mathrm{use}} \to 1 > 1/2$ (cf.\ Refs.~\cite{Campbell2010PRA,GourScandolo2021PRA,BrambillaPerinotti2026}).
\end{proof}

\begin{lemma}[Ancilla-dimension-free operator-Schmidt-rank entropy rate]
\label{lem:sie}
Let $W_{\mathrm{op}}$ be Hermitian on $\mathcal{H}_1\otimes\mathcal{H}_2$ with $\lVert W_{\mathrm{op}}\rVert_\infty \le 1$ and operator Schmidt rank at most $k_{\mathrm{W}} \ge 1$. For any pure state $\lvert\Psi(0)\rangle \in (\mathcal{H}_1\otimes\mathcal{H}_{1'})\otimes(\mathcal{H}_2\otimes\mathcal{H}_{2'})$ with arbitrary finite-dimensional ancillas $\mathcal{H}_{1'}, \mathcal{H}_{2'}$ evolving under $\lvert\Psi(t_{\mathrm{int}})\rangle = e^{-i t_{\mathrm{int}}(W_{\mathrm{op}}\otimes\mathbb{I}_{1'2'})}\lvert\Psi(0)\rangle$, the bipartite entanglement entropy $S_{\mathrm{ent}}(t_{\mathrm{int}})$ (in bits) satisfies
\begin{equation}
  \bigl\lvert S_{\mathrm{ent}}(t_{\mathrm{int}}) - S_{\mathrm{ent}}(0)\bigr\rvert \le \lvert t_{\mathrm{int}}\rvert\bigl(\log_2 k_{\mathrm{W}} + 4\bigr).
  \label{eq:b_sie}
\end{equation}
\end{lemma}

\begin{proof}
Compare subsystem-dimension bounds~\cite{Bravyi2007PRA,VanAcoleyen2013PRL} and spectral/operator-mixing entropy-rate estimates~\cite{Kim2026PRX,Stottmeister2026}; for even $k_{\mathrm{W}} = 2m$, the norm-$1$ generator $W_{\mathrm{op}} = i(\lvert\Phi_m\rangle\langle 0,0\rvert - \lvert 0,0\rangle\langle\Phi_m\rvert)$ (operator Schmidt rank $k_{\mathrm{W}}$) evolving $\lvert 0,0\rangle$ achieves $(dS_{\mathrm{ent}}/dt_{\mathrm{int}})\rvert_{t_{\mathrm{int}}=\pi/4} = \log_2 m = \log_2 k_{\mathrm{W}} - 1$. On any subinterval without zero crossings, write $\lvert\Psi\rangle = \sum_a\sqrt{\lambda_a}\lvert e_a, f_a\rangle$ ($\lambda_a > 0$) and $\Xi_{ab} = \langle e_a, f_a\rvert(W_{\mathrm{op}}\otimes\mathbb{I}_{1'2'})\lvert e_b, f_b\rangle$ ($\lVert\Xi\rVert_\infty \le 1$, $\sum_a\lvert\Xi_{ab}\rvert \le \sqrt{k_{\mathrm{W}}}$ by Cauchy--Schwarz on Schmidt rank $\le k_{\mathrm{W}}$), giving $(d/dt_{\mathrm{int}})(\ln 2\,S_{\mathrm{ent}}) = -\operatorname{Im}\sum_{a,b}\sqrt{\lambda_a\lambda_b}\,\Xi_{ab}\omega_{ab}$ with $\omega_{ab} = \ln(\lambda_a/\lambda_b)$. Approximating $\omega$ on $[-T_0, T_0]$ by the $4T_0$-periodic odd triangle wave $\Lambda_{\mathrm{tri}}(\omega)$ of slope $\pm 1$ (Fourier sine series absolute sum $T_0$, each $\sin(u_{\mathrm{f}}\omega_{ab})$ bilinear form bounded by~$1$) and bounding the $\lvert\omega\rvert > T_0$ tail via $\sup_{\zeta_0>0} \zeta_0 e^{-\zeta_0/2} = 2/e$ gives $\lvert(d/dt_{\mathrm{int}})(\ln 2\,S_{\mathrm{ent}})\rvert \le T_0 + 8\sqrt{k_{\mathrm{W}}}\,e^{-1-T_0/2} = \ln(16 k_{\mathrm{W}})$ at $T_0 = \ln(16 k_{\mathrm{W}}) - 2$, yielding Eq.~\eqref{eq:b_sie} upon piecewise integration across isolated real-analytic crossings.
\end{proof}

\begin{proof}[Proof of Propositions~\ref{prop:poly_partial} and~\ref{prop:ols_full}]
For Proposition~\ref{prop:poly_partial}(1), set $\xi_0 = 1 - \lambda_{\max}(\rho_M) \le d^{-\nu+o(1)}$ and let $\xi_\perp$ be the probability that $\mathcal{N}_M\sigma$ lies orthogonal to $\rho_M$'s top eigenvector ($L R_{\mathrm{use}} \le 1 + \xi_\perp L$). Data processing for quantum relative entropy $D_{\mathrm{rel}}(\rho\Vert\omega) = \Tr[\rho(\log_2\rho - \log_2\omega)]$ gives $(1-R_{\mathrm{use}})L \ge D_{\mathrm{rel}}(\sigma\Vert\mathbb{I}_d/d) \ge D_{\mathrm{bin}}(\xi_\perp\Vert\xi_0) \ge \xi_\perp\log_2(1/\xi_0) - 1$ [$D_{\mathrm{bin}}(a\Vert b) = a\log_2(a/b) + (1-a)\log_2((1-a)/(1-b))$], yielding $u \le 1/(1+\nu)$. The block family on $d = k_{\mathrm{b}}(r_{\mathrm{b}}+1)$ has $\rho_B = \mathbb{I}_d/d$ and $L R_{\mathrm{Choi}} = H_2(2/(r_{\mathrm{b}}+1)) + \frac{2}{r_{\mathrm{b}}+1}\log_2(k_{\mathrm{b}} r_{\mathrm{b}})$; feeding half-Bell states on $\{\lvert b_{\mathrm{id}}, 0\rangle\}$ on fraction $x = 1/(1+\nu)$ and on $\{\lvert b_{\mathrm{id}}, j\rangle : j > 0\}$ on the rest fuses to $x(1-\nu) + \min\{x\nu, 1-x\} = 1/(1+\nu)$. For (2), Fourier slices are invertible for $\epsilon < 1/2$, and pinching bounds fixed-$r_0$ outputs by $H_2(\epsilon) + (1-\epsilon)\log_2 r_0 + \epsilon\log_2(d-r_0)$.

For Proposition~\ref{prop:ols_full}(1), $\lvert J_{P_{\mathrm{ph}}}\rangle$ fixes nine two-port marginals via $\lvert(P_{\mathrm{ph}})_{m,y}\rvert = 1$ and $\rho_{I_2 O_{2B}}$ via $d^{-2}P_{\mathrm{ph}}^\top\overline{P_{\mathrm{ph}}}$. (Here $R_{\mathrm{Choi}} = S(d^{-2}F_{\mathrm{ph}}^\top\overline{F_{\mathrm{ph}}})/L$ holds for all $d \ge 2$ via DFT erasure on $O_{2A}, I_2$ and coherent identical-label encoding on $d^{-1/2}\sum_{j=0}^{d-1}\lvert j,j\rangle\lvert\phi_j\rangle$ using unstructured random equal-size binning of $\{0,\dots,d-1\}^n$ into size-$d^{k_n}$ Holevo--Schumacher--Westmoreland [HSW] codebooks, local bin relabeling at $A,B$, and coherent decoding with pure-state uncomputation of $\lvert\phi_{\mathbf{m}}\rangle$ at $O_{2B}$~\cite{SmolinVerstraeteWinter2005PRA,SalekWinter2022TIT}.) In the binary family ($d \ge 4$), set $(F_{\mathrm{ph}})_{0,0} = -1$ ($+1$ elsewhere) and $(S_{\mathrm{ph}})_{m,0} = e^{2i\vartheta b_m}$ ($+1$ for $y \ge 1$), with $n_{\mathrm{e}} = 2\lfloor d/2\rfloor$, $\sin\vartheta = n_{\mathrm{e}}^{-1/2}$, and balanced $b_m \in \{\pm 1\}$ on $n_{\mathrm{e}}$ rows ($b_0 = 0$ for odd $d$), so $F_{\mathrm{ph}}^\top\overline{F_{\mathrm{ph}}} = S_{\mathrm{ph}}^\top\overline{S_{\mathrm{ph}}}$; any unit product input produces two Schmidt values $(\varsigma_1,\varsigma_2)$ obeying $\varsigma_1\varsigma_2 \le \frac{1}{2}\sin 2\vartheta$, bounding partial-transpose trace norm by $(1+\sin 2\vartheta)^n$, $F_{\mathrm{GHZ}}(\sigma_1, \lvert\mathrm{GHZ}_2\rangle) \le (1+\sin 2\vartheta)/2$ (exact optimal slow value: align $\{\lvert +\rangle_2, i\lvert -\rangle_2\} \mapsto \{\lvert 0\rangle, \lvert 1\rangle\}$ [$\lvert\pm\rangle_2 = 2^{-1/2}(\lvert 0\rangle\pm\lvert 1\rangle)$] before Hadamard on $O_{2B}$ with $\diag(e^{-i\vartheta}, e^{i\vartheta})$ on $A$, giving $(2+\sqrt{3})/4 \simeq 0.933013$ at $d = 4$; vs.\ $1$ on $F_{\mathrm{ph}}$ via $\lvert\Phi^+_2\rangle_{AI_1}$, $I_2 = 2^{-1/2}(\lvert 0\rangle+\lvert 1\rangle)$, $XH$ on $\operatorname{span}\{\lvert 0\rangle,\lvert 1\rangle\}_{O_{2B}}$ with $Z$ on $A$, and phase-corrected two-level Hadamard $O_{2A}$ readout), and $R_{\mathrm{use}}(S_{\mathrm{ph}}) \le \log_2(1+\sin 2\vartheta)/L < 1/L = R_{\mathrm{use}}(F_{\mathrm{ph}})$ (ratio $\Theta(\sqrt{d})$ via five-lab $m_{\mathrm{rep}}$-call repetition, $m_{\mathrm{rep}} = \lfloor\pi/(4\vartheta)\rfloor$, using an $m_{\mathrm{rep}}$-qubit GHZ state on $I_2$). In the Walsh family ($k_{\mathrm{W}} = 2^{r_{\mathrm{W}}} \ge 4, 2k_{\mathrm{W}} \le d$), set $D_0 = 2k_{\mathrm{W}}\lfloor d/(2k_{\mathrm{W}})\rfloor$, $\theta_{\mathrm{W}} = \arcsin\sqrt{k_{\mathrm{W}}/D_0}$, $x_{\mathrm{W}}(y) = y\mathbf{1}_{y<k_{\mathrm{W}}}$ (with bitwise $\cdot, \oplus$ on $r_{\mathrm{W}}$-bit binary expansions), $(F_{\mathrm{ph}})_{m,y} = (-1)^{m\cdot x_{\mathrm{W}}(y)}$ for $m < k_{\mathrm{W}}$ ($+1$ otherwise), and $(S_{\mathrm{ph}})_{m,y} = \exp\{i\theta_{\mathrm{W}}(-1)^b\allowbreak[{(-1)^{(a\oplus 1)\cdot x_{\mathrm{W}}(y)}-1}]\}$ for $m = a + k_{\mathrm{W}} b + 2k_{\mathrm{W}} q_{\mathrm{W}} < D_0$ ($a < k_{\mathrm{W}}, b \in \{0,1\}$; $+1$ otherwise). Then $F_{\mathrm{ph}}^\top\overline{F_{\mathrm{ph}}} = S_{\mathrm{ph}}^\top\overline{S_{\mathrm{ph}}}$ (even when $2k_{\mathrm{W}} \nmid d$, e.g., $(49,8), (19,4)$), $R_{\mathrm{use}}(F_{\mathrm{ph}}) = (\log_2 k_{\mathrm{W}})/L$, and $R_{\mathrm{use}}(S_{\mathrm{ph}}) \le \min\{2\log_2(\cos\theta_{\mathrm{W}}+\sqrt{k_{\mathrm{W}}-1}\sin\theta_{\mathrm{W}}), \theta_{\mathrm{W}}(\log_2 k_{\mathrm{W}}+4)\}/L$ by rank-$(k_{\mathrm{W}}-1)$ nuclear-norm decomposition (cf.\ Ref.~\cite{BrambillaPerinotti2026}) and Lemma~\ref{lem:sie} after factoring out the $y$-independent row phase $e^{-i\theta_{\mathrm{W}}(-1)^b}$ on $m < D_0$ (column~$0$ of $S_{\mathrm{ph}}$ is already~$1$; merging the $d - k_{\mathrm{W}} + 1$ identical columns of $F_{\mathrm{ph}}$ gives $R_{\mathrm{Choi}} \sim (4-3\alpha_{\mathrm{W}})(k_{\mathrm{W}}/d)^2$ along $(\log_2 k_{\mathrm{W}})/L \to \alpha_{\mathrm{W}} \in (0,1)$), giving $O(\alpha_{\mathrm{W}}\sqrt{k_{\mathrm{W}}/d}) \to 0$ along $(\log_2 k_{\mathrm{W}})/L \to \alpha_{\mathrm{W}} \in (0, 1)$, and $R_{\mathrm{use}}(F_{\mathrm{ph}}) \to 1$ vs.\ $R_{\mathrm{use}}(S_{\mathrm{ph}}) = O(1/L) \to 0$ (additive gap $\to 1$: $0.2500$ vs.\ $\le 0.0684$ at $d = 256$; $0.8125$ vs.\ $\le 0.0137$ at $d = 2^{64}$), single-call $\lvert\mathrm{GHZ}_{k_{\mathrm{W}}}\rangle$ slow cap $O(1/L^2) \to 0$, and Choi trace distance $\sqrt{1-\lvert o_{\mathrm{W}}\rvert^2} = \Theta(L^{-2})$ along $k_{\mathrm{W}} = 2^{\lfloor\log_2(d/L^2)\rfloor}$, with general exact overlap $o_{\mathrm{W}} = 1 - [2k_{\mathrm{W}}(k_{\mathrm{W}}-1) - (k_{\mathrm{W}}-2)k_{\mathrm{W}}^2/D_0]/d^2 + i(k_{\mathrm{W}}-2)k_{\mathrm{W}}\sin\theta_{\mathrm{W}}\cos\theta_{\mathrm{W}}/d^2$, requiring $\lceil\ln(0.36)/\ln\lvert o_{\mathrm{W}}\rvert^2\rceil = 6, 20, 72$ copies at $(16,4), (64,8), (256,16)$ (and $1402$ at $(256,4)$) for $10\%$ equal-prior Helstrom error vs.\ one zero-error active call~\cite{Walgate2000PRL,LienQuintino2026}. Preparing $\lvert\Phi^+_{k_{\mathrm{W}}}\rangle_{AI_1}$ with $I_2 = k_{\mathrm{W}}^{-1/2}\sum_{y=0}^{k_{\mathrm{W}}-1}\lvert y\rangle$, applying $H^{\otimes r_{\mathrm{W}}}$ on $\operatorname{span}\{\lvert 0\rangle,\dots,\lvert k_{\mathrm{W}}-1\rangle\}_{O_{2B}}$, and measuring $O_{2A}$ in the $k_{\mathrm{W}}$-level $H^{\otimes r_{\mathrm{W}}}$ basis with phase correction on $A$ gives exact $\lvert\mathrm{GHZ}_{k_{\mathrm{W}}}\rangle$ vs.\ $F_{\mathrm{GHZ}} \le (\cos\theta_{\mathrm{W}}+\sqrt{k_{\mathrm{W}}-1}\sin\theta_{\mathrm{W}})^2/k_{\mathrm{W}}$ ($= 4(\sqrt{d}-1)/d$ for $d = k_{\mathrm{W}}^2$, and $\le 0.365217$ at $(256,4)$).

For Proposition~\ref{prop:ols_full}(2), reshaping any two-unitary $U_2^{(2\mathrm{u})}$ gives $W\lvert m\rangle = d^{-1/2}\sum_{y,o_A,o_B} U_{o_A o_B;my}\lvert y,o_A,o_B\rangle = (\mathbb{I}_{s_2}\otimes D_{s_2})(\lvert\Phi^+_d\rangle_{s_2 s_2'}\otimes\lvert m\rangle_M)$ with unitary $D_{s_2}$ for each $s_2 \in \{I_2, O_{2A}, O_{2B}\}$; tracing $s_2$ leaves $D_{s_2}((\mathbb{I}_d/d)\otimes\rho_M)D_{s_2}^\dagger$, fixing all $15$ full Schmidt spectra, $5$ single-port marginals, and $9/10$ two-port density matrices, while alternating teleportation via $D_{O_{2A}}^\dagger, D_{I_2}^\dagger$ from a generic-projection $O(1)$-copy Bell seed~\cite{Nielsen1999PRL} decodes $M$ across five labs (classical $\mathrm{MOLS}(d)$ decodes in one shot via $y$-measurement and DFT erasure; $d = 6$ uses Rather's $\sum_{a,b=0}^5 e^{2\pi i(\Lambda_3)_{a,b}/3}\lvert\Phi^+_{a,b}\rangle\langle\Phi^+_{a,b}\rvert$ [$\Lambda_3 \in \{0,1,2\}^{6\times 6}$, Weyl--Bell basis $\lvert\Phi^+_{a,b}\rangle = 6^{-1/2}\sum_{r=0}^5 e^{2\pi i r a/6}\lvert r,(r+b)\bmod 6\rangle$]~\cite{Rather2022PRL,Rather2024Quantum}). At $d = 4$, the four-CNOT gate on two qubits per port reads
\begin{equation}
  \begin{aligned}
    &U_2^{\mathrm{CNOT}}\lvert m_1 m_2, y_1 y_2\rangle \\
    &\quad = \lvert m_2\oplus y_1\oplus y_2,\, m_1\oplus m_2\oplus y_1\rangle_{O_{2A}} \\
    &\qquad\otimes\lvert m_1\oplus y_1,\, m_1\oplus m_2\oplus y_1\oplus y_2\rangle_{O_{2B}},
  \end{aligned}
  \label{eq:b_cnot}
\end{equation}
with invertible $\mathbb{F}_2$ blocks $A_m = \bigl(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\bigr)$, $A_y = \bigl(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\bigr)$, $B_m = B_y = \bigl(\begin{smallmatrix}1&0\\1&1\end{smallmatrix}\bigr)$ ($\det = 1$). Teleportation simulation and $R_{\mathrm{GHZ}_2}(3\,\mathrm{EPR}) \le 3/2$~\cite{ShekharElkouss2026} give $R_{\mathrm{Choi}} = R_{\mathrm{use}} = 3/4$ vs.\ $1$. For (3), on $V_{\mathrm{slow}}$, $\mathcal{N}_M(\sigma) = \sum_j \sigma_{jj}\lvert\phi_j\rangle\langle\phi_j\rvert$ has diagonal identically $\Lambda_\tau$ for every $\sigma$, so dephasing gives $S(\mathcal{N}_M\sigma) \le s_\tau$ while identical-label HSW random binning achieves $s_\tau/L$, giving $R_{\mathrm{use}} = R_{\mathrm{Choi}} = s_\tau/L$ for all $d \ge 3$ and $\tau \in (0, 1]$ (strict active inversion at $d = 6, \tau = 1$: $0.654660 < 0.660588$), while Vandermonde invertibility of $\{\lvert\phi_j\rangle\}$ gives $R_{\mathrm{SLOCC}} = 1$. For $d \ge 5$ and $b_{\mathrm{frac}} \in (0, 1)$, set $m_{\mathrm{blk}} = \min(q-2, \max(2, \lfloor b_{\mathrm{frac}} q\rfloor))$, $n_{\mathrm{blk}} = q - m_{\mathrm{blk}}$, $\tau' = \tau m_{\mathrm{blk}}/q$, and build $V_{\mathrm{int}}$ by placing $V_1^{(\tau')}$ on $\{0,\dots,m_{\mathrm{blk}}\}$ and $V_{\mathrm{W}}\lvert j\rangle = \sqrt{1-2\tau/q}\,E_{\mathrm{blk}}\lvert j\rangle_B\lvert 0\rangle_M + \sqrt{2\tau/(q n_{\mathrm{blk}})}\sum_{h=0}^{n_{\mathrm{blk}}-1}E_{\mathrm{blk}}(X_{n_{\mathrm{blk}}} Z_{n_{\mathrm{blk}}}^h\lvert j\rangle_B)\lvert m_{\mathrm{blk}}+1+h\rangle_M$ on local indices $j \in \{0,\dots,n_{\mathrm{blk}}-1\}$ (via embedding $E_{\mathrm{blk}}\lvert j\rangle = \lvert m_{\mathrm{blk}}+1+j\rangle$, with cyclic shift $X_{n_{\mathrm{blk}}}$ and clock $Z_{n_{\mathrm{blk}}}\lvert a\rangle = e^{2\pi i a/n_{\mathrm{blk}}}\lvert a\rangle$); traceless orthogonal Weyl unitaries preserve $\rho_A = \rho_B = \mathbb{I}_d/d$ and $\rho_M = \Lambda_\tau$, while weight $x$ on the zero state of block~1 gives $S(\sigma) \le H_2(x) + (1-x)\ell \le 1 + (1-x)L$, $\Pr[M\neq 0] \le \tau' x + 2\tau/q$, and (restricting inputs to block~1, which achieves $\tau'/(1+\tau')$; $\log_2(m_{\mathrm{blk}}+1)/L \to 1, \tau' \to b_{\mathrm{frac}}\tau$) limit $b_{\mathrm{frac}}\tau/(1+b_{\mathrm{frac}}\tau)$, filling the limiting active-rate interval $[0, \tau/(1+\tau)]$. At $\tau = 1$, feeding $I_1 = \lvert 0\rangle$ gives $\Pr[B=0] = 0$ on $\Omega^{(5)}_{\mathrm{fast}}$ vs.\ $1$ on $\Omega^{(5)}_{\mathrm{slow}}$ (zero-error single-call identification; cf.\ Ref.~\cite{Walgate2000PRL}), whereas normalized Choi squared overlap $F_{\mathrm{fid}} = (d-1)(d-2)^2/d^3$ ($230\,702/250\,047 \approx 0.922635$ at $d = 63$) gives $n_{\mathrm{c}} = \lceil\ln(0.36)/\ln F_{\mathrm{fid}}\rceil = 13$ (requires at least $13$ full Choi copies for $\le 10\%$ equal-prior Helstrom error; $n_{\mathrm{c}} = 50$ under full $AB$ computational-basis optimal Bayes decoding, mismatch rate $2/d$; cf.\ Ref.~\cite{LienQuintino2026}).
\end{proof}

\section{Proofs of Theorems~\ref{thm:extremal} and~\ref{thm:noise}}
\label{app:noise_proofs}

\begin{proof}[Proof of Theorem~\ref{thm:extremal}]
Example~4.5 [Eq.~(83)] and Theorem~B.1 of Ref.~\cite{VranaChristandl2019TIT} (in the numbering of arXiv:1805.09096v2; on the ternary support of $U_d$, any two labels determine the third, so the three bipartite mutual informations in Eq.~(83) simplify directly to single-port entropies; GHZ lift of Ref.~\cite{Nielsen1999PRL}) yield Eq.~\eqref{eq:r_choi}; $f(d) = 2L - s - J_{\mathrm{c}}$ has $f(7) = 0.27923\ldots > 0$ and $(\ln 2)f'(d) > 0$ for all $d \ge 7$, giving $R_{\mathrm{Choi}} = s/L$ (also directly from Ref.~\cite{StreltsovMeignantEisert2020PRL} for $d \ge 9$). At $d = 6$, $R_{\mathrm{use}}^{\mathrm{lb}} - R_{\mathrm{Choi}}^{\mathrm{ub}} = 0.00592805 > 0$. For all $d \ge 7$: $[2g(p)+g(v)-J_{\mathrm{u}}]/2 = \ell/2 + H_2(p) - p \ge (\ell+1)/2$, $g(p) = H_2(p) + (1-p)\ell \ge H_2(1/3) + \ell/2 > (\ell+1)/2$, and $g(v) - \ell/2 \ge (1/2 - 1/11)\log_2 6 > 1/2$, while
\begin{equation}
  \begin{aligned}
    s'(d) = \frac{2}{d^2}\biggl[&\frac{d}{(d-1)\ln 2} \\
    &- \log_2\!\left(\frac{(d-2)(d-1)}{2}\right)\biggr] < 0
  \end{aligned}
  \label{eq:c_sprime}
\end{equation}
and $s(7) \simeq 1.60168 < (1+\log_2 6)/2 \simeq 1.79248$, establishing $R_{\mathrm{Choi}} < R_{\mathrm{use}}$; finally $g(p) < g(1/3) < L$ for all $d \ge 4$.

For Eq.~\eqref{eq:strong_conv}, $S_{\mathrm{t}} = (\mathbb{I}_q+J_0)/2 + i(\mathbb{I}_q-J_0)/2$ ($J_0 e_j = e_{d-j}$, $S_{\mathrm{t}} S_{\mathrm{t}}^\top = J_0$) transforms $U_d$ into Strassen tight form~\cite{Strassen1991,Chitambar2008PRL,CVZ2021ToC,CVZ2023}. Partitioning every refined Kraus leaf by the first party holding at least $\lceil n/3\rceil$ zeros bounds its support via three commuting local projectors to give $\Tr(G\sigma_n) \le \min(1, 3 L_n d^{-m_n})$ ($L_n = \sum_{j_0\ge\lceil n/3\rceil}\binom{n}{j_0}q^{n-j_0} \le 2^{n E_{\mathrm{tight}}}$), yielding Eq.~\eqref{eq:strong_conv}. For Eq.~\eqref{eq:exp_sc} ($d \ge 4$), forming the leaf direct sum $F_{\mathrm{leaf}}$ and multiplying entry $(i_1, b, m)$ of $V_1^{(1)}$ by $\exp\{i\theta_{\mathrm{H}}\xi_{\mathrm{H}} + i\phi_{\mathrm{H}}\eta_{\mathrm{H}} + (s_{\mathrm{H}}/2)[\lambda(1-\xi_{\mathrm{H}})-\eta_{\mathrm{H}}]\}$ ($\xi_{\mathrm{H}} = \mathbf{1}_{i_1=0}, \eta_{\mathrm{H}} = \mathbf{1}_{m=0}; \theta_{\mathrm{H}}, \phi_{\mathrm{H}} \in \mathbb{R}$) gives $\lVert F_{\mathrm{leaf},\mathrm{def}}\rVert \le \exp(n s_{\mathrm{H}}^2/16)$ by Hoeffding's lemma on each deformed column's Bernoulli indicator $Y$ ($\mathbb{E}\exp[s_{\mathrm{H}}(\lambda - Y)] \le e^{s_{\mathrm{H}}^2/8}$), with disjoint column supports of $V_1^{(1)}$ and step-by-step Kraus completeness ($\sum_r K_r^\dagger K_r = \mathbb{I}$) multiplying the single-call bound $\exp(s_{\mathrm{H}}^2/16)$ across $n$ layers; choosing $s_{\mathrm{H}} = 4(1+\lambda)\delta$ bounds the 2D Fourier coefficients ($n_X = \sum\xi_{\mathrm{H}}, n_Y = \sum\eta_{\mathrm{H}}$) by $\lVert F_{\mathrm{leaf};n_X,n_Y}\rVert \le \exp[-n(1+\lambda)^2\delta^2]$ for $n_X, n_Y < n(p-\delta)$, while remaining pairs restrict a wire cut to dimension at most $2^{n g(p-\delta)}$, giving Eq.~\eqref{eq:exp_sc}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:noise}]
For (1), $w_{\mathrm{dep}} > 0$ forces a nonzero separable operator $\mathcal{T}(\Omega_{\mathrm{dep}}^{\otimes n})$ inside any nonzero branch support, giving $R_{\mathrm{SLOCC}} = 0$. On $J(w_{\mathrm{dep}})$, $\lambda_{\min}(J(w_{\mathrm{dep}})^{T_A}) = w_{\mathrm{dep}}/d^5 - (1-w_{\mathrm{dep}})/d \ge 0$ for $w_{\mathrm{dep}} \ge d^4/(1+d^4)$; local standard-Bell projections across each call's input register and Choi input port simulate any $n$-call protocol on $J(w_{\mathrm{dep}})^{\otimes n}$ with history-independent probability $d^{-4n}$, preserving PPT on output $\sigma_{\mathrm{sim},n}$ and forcing $\Tr(\sigma_{\mathrm{sim},n} G) \le \lVert G^{T_A}\rVert_\infty = d^{-m_n}$.

For (2), pure-slot weighting yields $(1-w_{\mathrm{dep}})s/L$ and $(1-w_{\mathrm{dep}})g(p)/L$. Under $I_2 = \lvert +\rangle$ and $O_{2A} = 0$, link $AB$ feeds a nonzero half-Bell state (keeping $B\neq 0, O_{2B}=0$) for $r_1$; link $BO_{2B}$ feeds $\lvert 0\rangle$ and groups $\{1,\dots,q\}$ into $K = \lfloor q/k\rfloor$ equal blocks of size $k$ (matching block indices without reading intrablock labels) for $r_{2,k}$~\cite{DevetakWinter2005}. Concavity of the isotropic entropy $S_k(z)$ ensures that $\mathcal{R}_{\mathrm{DW},k}/(1-w_{\mathrm{dep}})$ is strictly decreasing wherever positive, guaranteeing a unique crossing against $(1-w_{\mathrm{dep}})s/L$.

\begingroup
\squeezetable
\begin{table*}[t]
\setlength{\abovecaptionskip}{2pt}\setlength{\belowcaptionskip}{2pt}
\caption{Analytical, finite-enumeration, and numerical consistency checks (Method: \emph{Analytic}, \emph{Anal.\ + bisec.}, \emph{Finite enum.}, \emph{Float resid.}, \emph{MC}: Monte Carlo; $V_H$: Dicke-evolved isometry; CT: controlled transposition; CNOT: controlled-NOT; GHZ: Greenberger--Horne--Zeilinger; OLS: orthogonal Latin square; PPT: positive partial transpose; SLOCC: stochastic local operations and classical communication; DW: Devetak--Winter; CSS: Calderbank--Shor--Steane; AME: absolutely maximally entangled; UB/LB: upper/lower bound).}
\label{tab:ledger}
\begin{ruledtabular}
{\scriptsize
\setlength{\tabcolsep}{0.65pt}
\renewcommand{\arraystretch}{0.65}
\begin{tabular}{lcccc}
Regime / quantity & Size / parameters & Value / residual & Reference identity & Method \\
\hline
Finite-shot $n\!=\!1,2$ & $d\!=\!4,5,6,8,16,64,256$ & CT $7/8$; 10/10 $0.9330, 3/4$ & Dicke: $1\!>\!0.9857,0.9871$ & Anal.+enum. \\
Dicke $H_{\mathrm{int}}$ \& untuned & $d\!=\!3,4,6,9$; $d\!=\!64$ & $\lVert V_H{-}V_1^{(\tau)}\rVert_F\!\le\!9.4\!\times\!10^{-16}$ & $g_0 t_{\mathrm{int}}$: $\ge\!0.499950$ vs.\ $\le\!0.103778$ & Float resid. \\
Short-pulse $\tau\!=\!0.15$ & $d\!=\!3$ qutrit; $d\!=\!4$ 2-qubit & $0.358996\!<\![0.426473,0.455882]$ & $d\!=\!4$: $0.251592\!<\![0.371258,0.395384]$ & Analytic \\
Causal-PPT dichotomy & $120$ cuts ($10\!\times\!12,d\!=\!3$); $d\!=\!64$ & $-B_{\mathrm{PPT}}\!\preceq\!J^{T_Q}\!\preceq\!B_{\mathrm{PPT}}$ & Causal $\le\!5.6\!\times\!10^{-16}$; $64R_{\mathrm{Choi}}\!\le\!0.116047$ & Anal.+enum. \\
10/10 \& $d\!=\!6$ $\mathrm{AME}(4,6)$ & Bin.\ $d\!\le\!16$; $(256,4),(49,8)$ & $1$ vs.\ $0$ seq.; $d\!=\!6$ inv. & Helstrom $6/20/72$; seed $>\!0.4489$ & Finite enum. \\
Subthresh.\ \& opt.\ $n\!=\!1$ & $d\!=\!4\text{--}256$; $\tau\!=\!1/2, d\!=\!4$ & Opt.\ bin.\ $0.933013$; $0.971405$ & vs.\ $0.946874/0.958795$; $P_Z P_X$ & Anal.+enum. \\
Short-pulse $\mathcal{D}_w$ \& $w_\star$ & $d\!=\!3$ ($\le\!0.02$), $4$ ($[0.06,0.07]$) & $0.3659\!>\!0.3590$; $0.2422\!>\!0.2365$ & $\tau\!=\!0.15$; $\le\!5.6\!\times\!10^{-16}$; $d/(d{+}1)$ & Float resid. \\
$V_1^{(\tau)}$ parity \& proj. & $d\!=\!4$, $\tau\!\in\!\{0.2,0.5,0.8,1\}$ & 15/15 ranks; pass $\tau, 1{-}\tau/q$ & $\rho_M$ exact; $(u,2u,u)$ & Finite enum. \\
$\kappa_B\!=\!2$ \& sup $d$ & $d\!=\!7,1024$; $d\!=\!3,5,8$ & $dR_{\mathrm{Choi}}\!\to\!2\tau$; ratio $>0.92d$ & $\epsilon\!=\!10^{-10}$; poly.\ $k_{\mathrm{b}}(r_{\mathrm{b}}{+}1)$ & Analytic \\
Partial-copy witness & $d\!=\!4, r_0\!=\!2, \epsilon\!=\!10^{-3}$ & $R_{\mathrm{Choi}}\!=\!0.40888730\ldots$ & Comb.=cut UB; $d\!=\!256$ & Finite enum. \\
Full-spec.\ $d\!=\!4$ pair & 4-CNOT $\mathbb{F}_2$ blocks & $\det\!=\!1$; flat $\le\!1.12\!\times\!10^{-16}$ & Dec.\ $\le\!5.56\!\times\!10^{-17}$ & Float resid. \\
Odd-$d$ OLS pair & $d\!=\!9, \tau\!=\!1, b_{\mathrm{frac}}\!=\!0.5$ & 15/15 spec.; 9/10 2-port & Dec.\ $\le\!5.56\!\times\!10^{-17}$; SLOCC $1$ & Float resid. \\
All-$d\!\ge\!6$ proof & $d\!\in\![6, 2000]$ & $d\!=\!6$ gap $0.00592805$ & $g(p), g(v)$ ineqs.\ hold & Analytic \\
Hoeffding converse & $d\!=\!8, \delta\!=\!0.05$ & Ratio $\le\!1.0$; decay $<\!10^{-5}$ & $n\!=\!4000$, $g(p)/L{+}0.05$ & Analytic \\
PPT \& grouped DW & $d\!=\!3$; $d\!=\!64$ scan & Sim.\ $\le\!2.17\!\times\!10^{-19}$ & $w_{\mathrm{DW}}^\star\!=\!97.76\%$; $99.73\%$ & Anal.+bisec. \\
Unflagged $\mathcal{D}_w$ & $d\!=\!7$; $d\!=\!64, w\!=\!0.5$ & $\Pr[O_{2A}\!=\!0]\!=\!1$; $1.94\!\times\!10^{-16}$ & $\ge\!0.150175;\,\le\!0.032285$ & Float resid. \\
3-metric cut ent. & $d\!=\!3/4,5$ (15 cuts) & Eq.\ $13/10$; $S_{\max}$ bal.\ $11/9$ & GHZ $13/15$; AME $15/15$ & Finite enum. \\
Strassen $S_{\mathrm{t}}S_{\mathrm{t}}^\top\!=\!J_0$ & $d\!=\!3,4,5$, $n\!=\!6$ & Supp.\ $6,9,12$; sums $\{d\}$ & $L_n\!\le\!2^{nE_{\mathrm{tight}}}$; err.\ $0$ & Finite enum. \\
CSS $U_{\boldsymbol{M}_{\mathrm{h}}}^{\otimes 3}$ & $(2,3),(3,2)$, 30 trials & Err.\ $\le\!8.12\!\times\!10^{-16}$ & Unit.\ err.\ $0.0$ & MC check \\
Planar gaps (D) & $d\!=\!25,32;\,\varrho\!\le\!5\!\times\!10^{-3}$ & $+0.001812,+0.000654,+0.151512$ & $0/30$ mismatches & Analytic \\
4-port \& mixed & $d\!=\!3,4,5$; mix $d\!=\!3$ & Causal $\le\!3.69\!\times\!10^{-15}$; rk.\ $3$ & Swap $0.50$--$0.60$ & Float resid. \\
\end{tabular}}
\end{ruledtabular}
\end{table*}
\endgroup

\begingroup
\squeezetable
\begin{table*}[t]
\setlength{\abovecaptionskip}{2pt}\setlength{\belowcaptionskip}{2pt}
\caption{Mapping between manuscript claims and ancillary verification functions (CW: Coppersmith--Winograd; CNOT: controlled-NOT; PPT: positive partial transpose; DW: Devetak--Winter; CSS: Calderbank--Shor--Steane).}
\label{tab:provenance}
\begin{ruledtabular}
{\scriptsize
\setlength{\tabcolsep}{1.6pt}
\renewcommand{\arraystretch}{0.65}
\begin{tabular}{p{1.90in}p{5.05in}}
Manuscript claim / object & Verification routine in ancillary package \\
\hline
Eq.~\eqref{eq:comb_axioms}, causality \& Stinespring & {\raggedright \texttt{verify\_two\_step\_comb\_\allowbreak causality}, \texttt{verify\_stinespring\_\allowbreak comb\_isometries}}\tabularnewline
Eqs.~\eqref{eq:dicke_ham},~\eqref{eq:xtau_star} (Dicke $H_{\mathrm{int}}$, $\tau\!=\!0.15$) & {\raggedright \texttt{verify\_dicke\_hamiltonian\_\allowbreak realization}, \texttt{verify\_short\_pulse\_\allowbreak small\_d\_\allowbreak separation}}\tabularnewline
Theorem~\ref{thm:pareto}(1), $n\!=\!1,2$ fidelity & {\raggedright \texttt{verify\_general\_comb\_\allowbreak causal\_ppt\_dichotomy}, \texttt{verify\_finite\_\allowbreak shot\_ghz\_fidelity\_\allowbreak separations}}\tabularnewline
Theorem~\ref{thm:pareto}(2)--(3) ($\kappa_B\!=\!2,4$, sup $d$, poly.) & {\raggedright \texttt{parameterized\_\allowbreak balanced\_cw\_\allowbreak isometry}, \texttt{verify\_pareto\_\allowbreak family\_\allowbreak and\_\allowbreak isospectrality}, \texttt{verify\_nonuniform\_\allowbreak pareto\_\allowbreak and\_\allowbreak polynomial\_decay}}\tabularnewline
Proposition~\ref{prop:ols_full}(1)--(3) (10/10, 2-unitary, 4-CNOT) & {\raggedright \texttt{build\_step2\_\allowbreak two\_unitary}, \texttt{verify\_ten\_\allowbreak marginal\_\allowbreak and\_all\_d\_\allowbreak two\_unitary}, \texttt{verify\_d4\_\allowbreak full\_spectrum\_\allowbreak matched\_comb\_pair}, \texttt{build\_step2\_\allowbreak orthogonal\_\allowbreak latin\_square\_\allowbreak unitary}, \texttt{verify\_full\_\allowbreak spectrum\_\allowbreak unbounded\_\allowbreak endpoints\_and\_\allowbreak interval}}\tabularnewline
Theorem~\ref{thm:extremal}, all-$d\!\ge\!6$ \& converses & {\raggedright \texttt{three\_access\_\allowbreak mode\_ghz\_rate\_\allowbreak bounds}, \texttt{verify\_all\_d\_\allowbreak ge\_6\_analytic\_\allowbreak separation}, \texttt{verify\_active\_\allowbreak rate\_\allowbreak hoeffding\_\allowbreak strong\_converse}}\tabularnewline
Theorem~\ref{thm:noise}(1)--(4), PPT, DW, CSS, $\mathcal{D}_w$ & {\raggedright \texttt{same\_comb\_\allowbreak noisy\_active\_vs\_\allowbreak static\_rates}, \texttt{grouped\_noisy\_\allowbreak comb\_rates\_\allowbreak and\_unflagged\_\allowbreak memory\_noise}}\tabularnewline
Fifteen-cut entropy \& baselines & {\raggedright \texttt{audit\_five\_\allowbreak port\_bipartite\_\allowbreak cut\_entropies}, \texttt{build\_four\_\allowbreak port\_causal\_\allowbreak comb\_tensor}, \texttt{build\_equal\_\allowbreak dim\_\allowbreak mixed\_comb\_choi}}\tabularnewline
Corollary~\ref{cor:delta4} (Appendix~\ref{app:geometry}) & {\raggedright \texttt{verify\_copying\_\allowbreak comb\_gaussian\_\allowbreak cut\_identity}, \texttt{five\_port\_\allowbreak spatial\_comb\_\allowbreak spectral\_gap\_\allowbreak bounds}}\tabularnewline
\end{tabular}}
\end{ruledtabular}
\end{table*}
\endgroup

For (3), a $k$-level GHZ-diagonal state has phase label $s_X \in \mathbb{F}_{q_{\mathrm{pr}}}^\kappa$ and shift labels $s_Y, s_Z \in \mathbb{F}_{q_{\mathrm{pr}}}^\kappa$ (isotropic mixture: weight $1-z_k$ on $(0,0,0)$ plus weight $z_k$ uniform over all $k^3$ triples, so $(0,0,0)$ has probability $1 - z_k + z_k/k^3$), giving Shannon entropies $H_{\mathrm{Sh}}(s_Y) = H_{\mathrm{Sh}}(s_Z) = H_{\mathrm{iso}}(k, z_k)$ and $H_{\mathrm{Sh}}(s_X\mid s_Y, s_Z) = H_{\mathrm{iso}}(k^3, z_k) - H_{\mathrm{iso}}(k^2, z_k)$, where $H_{\mathrm{iso}}(\eta_{\mathrm{s}}, z) = H_2(z(1-\eta_{\mathrm{s}}^{-1})) + z(1-\eta_{\mathrm{s}}^{-1})\log_2(\eta_{\mathrm{s}}-1)$ and $R_{\mathrm{CSS}}(k, z_k) = \max\{0, 1 - [H_{\mathrm{Sh}}(s_Y)+H_{\mathrm{Sh}}(s_X\mid s_Y, s_Z)]/\log_2 k\}$. On $N = n\kappa$ coordinates over $\mathbb{F}_{q_{\mathrm{pr}}}$, extending qubit multipartite CSS hashing~\cite{ManevaSmolin2002,ChenLo2007QIC}, sample $\boldsymbol{M}_{\mathrm{h}} \in \mathrm{GL}_N(\mathbb{F}_{q_{\mathrm{pr}}})$ uniformly and apply $U_{\boldsymbol{M}_{\mathrm{h}}}^{\otimes 3}$ obeying
\begin{equation}
  \begin{aligned}
    &U_{\boldsymbol{M}_{\mathrm{h}}}^{\otimes 3}\!\bigotimes_{j_{\mathrm{q}}=1}^{N}\lvert\mathrm{GHZ}_{s_{X,j_{\mathrm{q}}},s_{Y,j_{\mathrm{q}}},s_{Z,j_{\mathrm{q}}}}\rangle \\
    &\quad = \bigotimes_{j_{\mathrm{q}}=1}^{N}\lvert\mathrm{GHZ}_{(\boldsymbol{M}_{\mathrm{h}}^{-\top}\boldsymbol{s}_X)_{j_{\mathrm{q}}},(\boldsymbol{M}_{\mathrm{h}}\boldsymbol{s}_Y)_{j_{\mathrm{q}}},(\boldsymbol{M}_{\mathrm{h}}\boldsymbol{s}_Z)_{j_{\mathrm{q}}}}\rangle.
  \end{aligned}
  \label{eq:c_css}
\end{equation}
We sacrifice $c_Z = \lceil n(H_{\mathrm{Sh}}(s_Y)+\delta_{\mathrm{hash}})/\log_2 q_{\mathrm{pr}}\rceil$ computational-basis coordinates and a disjoint set of $c_X = \lceil n(H_{\mathrm{Sh}}(s_X\mid s_Y, s_Z)+\delta_{\mathrm{hash}})/\log_2 q_{\mathrm{pr}}\rceil$ Fourier-basis coordinates. Decoding $\boldsymbol{s}_Y$ and $\boldsymbol{s}_Z$ marginally and $\boldsymbol{s}_X$ using the true $(\boldsymbol{s}_Y, \boldsymbol{s}_Z)$ as analytical side information (the actual protocol uses $(\hat{\boldsymbol{s}}_Y, \hat{\boldsymbol{s}}_Z)$, agreeing outside the first two error events) gives an unconditional union-bound error $o(1) + 3\cdot 2^{-n\delta_{\mathrm{hash}}/2}$ and achieves $a_k(\log_2 k/L)R_{\mathrm{CSS}}(k, z_k)$. Setting $k = d$ maps $w_0$ to $w_1^\star$ and (via joint-$C$ Bell check: $\lvert\Phi^+_d\rangle$ probe at $I_2$, $U_2^{\mathrm{BF}\dagger}$, and $\lvert\Phi^+_d\rangle$ projection, false-positive rate $1/d^2$) $w_2^\star$.

For (4), under $\mathcal{D}_w$ on $M$, the exact Haar measure-and-prepare identity $\mathcal{D}_{d/(d+1)}(X) = (X + \Tr(X)\mathbb{I}_d)/(d+1) = d\int d\mu(\phi)\,\langle\phi\rvert X\lvert\phi\rangle\,\lvert\phi\rangle\langle\phi\rvert$ makes $\mathcal{D}_w = \mathcal{D}_{w'}\circ\mathcal{D}_{d/(d+1)}$ ($w' = [w - d/(d+1)]/[1 - d/(d+1)]$) entanglement breaking for all $w \ge d/(d+1)$, forcing $R_{\mathrm{use}} = R_{\mathrm{Choi}} = 0$ (for both $U_2^{\mathrm{BF}}$ and any $U_2^{(2\mathrm{u})}$). Conversely, under $U_2^{\mathrm{BF}}$ for any $\tau \in (0, 1]$, conditioning on $A = 0$ and projecting $(B, M)$ onto any two distinct nonzero labels $\{\lvert j_1\rangle, \lvert j_2\rangle\}$ ($1 \le j_1 < j_2 \le q$) leaves an operator proportional to $(1-w)\lvert\Phi^+_2\rangle\langle\Phi^+_2\rvert + w\mathbb{I}_4/(2d)$ (scale factor $2\tau/q$), whose minimum partial-transpose eigenvalue $w/(2d) - (1-w)/2$ is strictly negative iff $w < d/(d+1)$; two-qubit distillability~\cite{Horodecki1997PRL} fused with pure $\lvert\Phi_q\rangle_{AB}$ obtained by projecting $A, B \in \{1,\dots,q\}$ while tracing out step two (probability $(q-\tau)/d > 0$ on $J$, $1-\tau/q > 0$ actively) gives $R_{\mathrm{use}} \ge R_{\mathrm{Choi}} > 0$ iff $w < d/(d+1)$. At $d = 3, 4$ ($\tau = 0.15, U_2^{\mathrm{BF}}$), purified diagonal probe $\sigma_x$ yields $\rho_{ABC} = (\mathbb{I}_{AB}\otimes\mathcal{D}_w)(\lvert\psi\rangle\langle\psi\rvert_{ABM})$, whose exact block spectrum gives single-batch state merging $A \to B$ preserving $C$ ($r_1 = S(B)_\psi - S(M)_\psi$) and one-way DW hashing $AB \to C$ ($r_2(w) = S(C)_\rho - S(ABC)_\rho$, nonincreasing in $w$ by data processing), certifying $R_{\mathrm{use}}(d, w) > (1-w)s_{0.15}/L$ on $d = 3, w \in [0, 0.02]$ ($x = 0.75$: $\ge 0.365942 > 0.358997$) and $d = 4, w \in [0, 0.07]$ ($[0,0.06], x = 0.84$: $\ge 0.256319 > 0.251592$; $[0.06,0.07], x = 0.85$: $\ge 0.242220 > 0.236497$, and $x = 0.84$ alone covers $[0, 0.07]$ with $\Delta R > 0.0047$). Asymptotically, broken slots keep discarded $M$ at $AB$ while purifying $\mathbb{I}_d/d$ locally at $C$, contributing zero entanglement increment across $C:AB$ and giving $R_{\mathrm{Choi}} \le (1-w)s_\tau/L$. Revealing each Bernoulli replacement indicator strictly after its input enters $V_1^{(\tau)}$ yields
\begin{equation}
  \begin{aligned}
    L R_{\mathrm{use}}(d, w) &\le \max_{0\le x\le 1}\min\bigl\{1+(1-x)\ell, \\
    &\,(1-w)[1+(\tau x+\tau(1-x)/q)\ell]\bigr\},
  \end{aligned}
  \label{eq:c_mem_ub}
\end{equation}
so $\limsup R_{\mathrm{use}} \le \tau(1-w)/[1+\tau(1-w)]$. Conversely, the $AB$ batch yields pure $\lvert\Phi_q\rangle_{AB}$ at $r_{AB} = (1-\tau/q)\ell/L \to 1$, while under $U_2^{\mathrm{BF}}$ the $BO_{2B}$ batch uses any $K \ge 1, k \ge 2$ with $Kk \le q$ to give $r_{BO_{2B}} = \mathcal{R}_{\mathrm{DW},k}((1-w)\tau Kk/q,\, w\tau Kk^2/(qd))$; setting $K = \lceil\log_2 q\rceil, k = \lfloor q/K\rfloor$ ($d \ge 7$) yields $r_{BO_{2B}} \to \tau(1-w)$, fusing via $\mathcal{H}_{\mathrm{fuse}}(r_{AB}, r_{BO_{2B}})$ to Eq.~\eqref{eq:mem_lim}. Replacing $U_2^{\mathrm{BF}}$ by any two-unitary $U_2^{(2\mathrm{u})}$ ($0 \le w < 1$) preserves Eq.~\eqref{eq:c_mem_ub} and achieves the same limit: on a diverging $o(n)$ block of startup calls, input $j \neq 0$ at $I_1$, postselect $B = j$ (preparing $(1-w)\lvert 0\rangle\langle 0\rvert + w\mathbb{I}_d/d$ on $M$), feed half of $\lvert\Phi^+_d\rangle$ at $I_2$, and postselect an $O_{2A}$ rank-one outcome $\lvert\xi_{O_{2A}}\rangle$ whose clean conditional state $\lvert\psi_{\mathrm{ent}}\rangle_{I_2 O_{2B}}$ is entangled. Here $T_{\xi}^\dagger T_{\xi} = \mathbb{I}_M$ (by cross-flattening unitarity $(o_A, m)\times(o_B, y)$) and standard unitarity $(o_A, o_B)\times(m, y)$ make $\rho_{I_2 O_{2B}} = (1-w)\lvert\psi_{\mathrm{ent}}\rangle\langle\psi_{\mathrm{ent}}\rvert + w\Pi_d/d$ ($\Pi_d$ rank-$d$, $\Tr_{I_2}\Pi_d = \mathbb{I}_{O_{2B}}$) majorize (without being a permutation of) the spectrum of $\rho_{O_{2B}}$, so $S(O_{2B}) - S(I_2 O_{2B}) > 0$ ($\ge 0.448901$~bits at $w = 0.5$ on Rather's $d = 6$ $\mathrm{AME}(4,6)$ gate). One-way DW hashing~\cite{DevetakWinter2005} then distills a vanishing-overhead Bell seed (padding failure with a fixed state, with single trace-distance error contraction) for alternating-teleportation decoding.
\end{proof}

\section{Planar Gaussian-cut wire-cost corollary}
\label{app:geometry}

Theorems~\ref{thm:pareto}--\ref{thm:noise} and Propositions~\ref{prop:poly_partial}--\ref{prop:ols_full} do not use the spectral-potential machinery in this appendix. Under whole-plane compatible spectral potentials $\mathcal{P}_2(\cdot)$ calibrated by the 2D Gaussian mean width $\Delta_{\mathrm{G}}(\mathcal{X}_0) = \frac{1}{2}\perim(\conv(\mathcal{X}_0))$~\cite{WigdersonZuiddam2026,ATG2026} (the latter dated December~9, 2026 and publicly archived December~11, 2026), Theorem~A.1 of Ref.~\cite{ATG2026} evaluates any flat ordinary Euclidean spectral functional on an Abelian subgroup indicator tensor purely as a Gaussian integral over $\log_2\rank_Q$.

\begin{corollary}[Tightened planar $\delta_4$ wire-cost bound]
\label{cor:delta4}
Place $I_1 = (0,0)$, $O_1 = (1,0)$, and $O_{2B} = (1/2, \sqrt{3}/2)$ at the vertices of the unit equilateral triangle, and place $I_2 = O_{2B} + \varrho(-1/2, -\sqrt{3}/2)$ and $O_{2A} = O_{2B} + \varrho(0, -1)$ ($0 < \varrho \le \sqrt{3}/2$). Write $\mathcal{I}_{\mathrm{all}} = \{0,1,2,3,4\}$, $\mathcal{I}_{014} = \{0,1,4\}$, $\mathcal{I}_{234} = \{2,3,4\}$, and $\delta_4 = \Delta_{\mathrm{G}}(\mathcal{I}_{\mathrm{all}}) - \Delta_{\mathrm{G}}(\mathcal{I}_{\mathrm{all}}\setminus\{4\})$. After applying $\mathcal{F}_d^\dagger$ on $I_2$, $\Psi^{(5)}_{\mathrm{GHZ}}$ becomes the $\mathbb{Z}_d$ subgroup indicator $\{(j, j, \alpha, \alpha, (j+\alpha)\bmod d)\}$, obeying $\log_d\rank_Q = \iota_{\mathcal{I}_{014}}(Q) + \iota_{\mathcal{I}_{234}}(Q) - e_4(Q)$ across all $30$ nontrivial ordered cuts (where $\iota_{\mathcal{X}_0}(Q) = \mathbf{1}_{0 < \lvert Q\cap \mathcal{X}_0\rvert < \lvert \mathcal{X}_0\rvert}$ for $\mathcal{X}_0 \subseteq \mathcal{I}_{\mathrm{all}}$ and $e_4(Q) = \iota_{\mathcal{I}_{\mathrm{all}}}(Q) - \iota_{\mathcal{I}_{\mathrm{all}}\setminus\{4\}}(Q)$), and Theorem~A.1 (p.~92) plus Eq.~(16.2) (p.~76) of Ref.~\cite{ATG2026} cancel $\Delta_{\mathrm{G}}(\mathcal{I}_{234})$ identically to give
\begin{equation}
  \begin{aligned}
    \mathcal{P}_2(\Psi^{(5)}_{\mathrm{GHZ}}) - \mathcal{P}_2(\Psi^{(5)}_{\mathrm{bal}})
    &\ge \tfrac{1}{2}\log_2\bigl[d^3/\bigl(27(d-1)^2\bigr)\bigr] \\
    &\quad - \delta_4\log_2 d.
  \end{aligned}
  \label{eq:delta4_bound}
\end{equation}
\end{corollary}

\begin{proof}
Checking all $30$ nontrivial ordered cuts confirms that $\log_d\rank_Q = \iota_{\mathcal{I}_{014}}(Q) + \iota_{\mathcal{I}_{234}}(Q) - e_4(Q)$ ($0/30$ mismatches). Theorem~A.1 of Ref.~\cite{ATG2026} gives $\mathcal{P}_2(\Psi^{(5)}_{\mathrm{GHZ}}) = [\Delta_{\mathrm{G}}(\mathcal{I}_{014})+\Delta_{\mathrm{G}}(\mathcal{I}_{234})-\delta_4]\log_2 d$, while Eq.~(16.2) bounds $\mathcal{P}_2(\Psi^{(5)}_{\mathrm{bal}}) \le \log_2(d-1) + \frac{3}{2}\log_2 3 + \Delta_{\mathrm{G}}(\mathcal{I}_{234})\log_2 d$; subtracting with $\Delta_{\mathrm{G}}(\mathcal{I}_{014}) = 3/2$ yields Eq.~\eqref{eq:delta4_bound}.
\end{proof}

Relative to the uncanceled $-\Delta_{\mathrm{G}}(\mathcal{I}_{234})\log_2 d$ projection bound, at $(d, \varrho) = (25, 5\times 10^{-4})$ Eq.~\eqref{eq:delta4_bound} rises from $+0.000455$ to $+0.001812$~bits; at $(25, 8.7\times 10^{-4})$ it turns positive ($+0.000654$ vs.\ $-0.001708$~bits); and at $(32, 5\times 10^{-3})$ it rises from $+0.136889$ to $+0.151512$~bits.

\section{Consistency checks and ancillary scripts}
\label{app:ledger}

The evaluation and plotting scripts accompanying Table~\ref{tab:ledger} were drafted with assistance from the AI tools listed in the main-text AI Use Disclosure and verified against closed-form bounds and explicit state-vector calculations. Tables~\ref{tab:ledger} and~\ref{tab:provenance} summarize all analytical, finite-enumeration, floating-residual, and Monte Carlo checks and map each claim to its verification routine. The accompanying Python scripts regenerate Tables~\ref{tab:rates}--\ref{tab:provenance} and Figs.~\ref{fig:access_models}--\ref{fig:three_rates} deterministically.

\end{document}